\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=6.12in,height=8.87in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,mathtools}
\usepackage{microtype,fancyhdr,xcolor,enumitem}
\usepackage{url}
\definecolor{linkink}{HTML}{194867}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
 pdfauthor={Saman Farhat},pdftitle={First and final partners in serial symmetric basis exchange},
 pdfsubject={Exchange of bases in finite matroids}]{hyperref}
\usepackage{bookmark}

\setlist{itemsep=3pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\vect}[1]{\mathtt{#1}}
\newcommand{\swap}{\longleftrightarrow}
\newcommand{\ones}{\mathbf{1}}
\newcommand{\dd}{\mathbin{\dot\cup}}
\newcommand{\pl}{\mathcal{P}}
\newcommand{\types}{\mathcal{T}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{First and final partners in basis exchange}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={First and final partners in serial symmetric basis exchange},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{First and final partners in serial symmetric basis exchange}{Saman Farhat}

\begin{abstract}
Two bases of a matroid can exchange any prescribed subset of the first
for a suitable subset of the second. Carrying out the exchange one
pair at a time, with both sets remaining bases, may be impossible.
We study the obstruction in which every element that can be received
in the first step is absent from every suitable final set.
For a prescribed set of size \(k>0\), such examples exist among the
matroids representable over a field of characteristic \(p>0\)
exactly when \(p\mid k\) and \(k\ge 2p\).
It never happens in characteristic zero. The least possible rank for this obstruction is
\(k+3\), with two exceptions of rank \(k+4\) in characteristic two:
size four when the field contains no subfield of four elements, and
size six over the two-element field. For four prescribed elements in a
binary matroid, one representable over the two-element field, a
computer-assisted classification shows that this obstruction accounts
for every failure. In a failure, five exchanges suffice to reach some
suitable final set and six suffice to reach any specified one. Both
bounds are sharp even when elements outside the prescribed set may
take part in intermediate exchanges.
\end{abstract}
\section{When can a first partner stay?}\label{sec:intro}

Two people each hold a basis of the same vector space. One marks four
vectors to give to the other. They can always find four partners for
a simultaneous trade. Now require that they trade one pair at a time
and that both keep a basis at every step. Even if they can choose both
orders, the very first trade can force them to use a vector that must
go back. We ask which fields and dimensions allow this obstruction,
and how much time it costs. Every single trade can leave both people
with a basis. The difficulty is the choice: in four trades a vector
received first cannot be returned, and it may belong to no acceptable
final set.

We work with finite matroids. A \emph{matroid} consists of a finite ground
set and a nonempty family of independent subsets, closed under taking
subsets, with the following augmentation property. If \(I,J\) are
independent and \(|I|<|J|\), some element of \(J\setminus I\) can be
added to \(I\) while preserving independence. A \emph{basis} is a maximal
independent set. All bases have the same size, the \emph{rank} of the
matroid. A matrix defines a matroid on its column labels by linear
independence. We call such a matroid \emph{representable} over the
underlying field, and \emph{binary} when this field can be \(\FF_2\).
We also speak of labels when we regard elements as columns.

Let \(A,B\) be bases. We call \(A\) the left basis and \(B\) the right
basis, and the two current bases the holdings.
We write \(A-X+Y=(A\setminus X)\cup Y\),
omitting braces for single elements. A \emph{symmetric exchange}
\(a\swap b\) replaces \(A,B\) by \(A-a+b,B-b+a\), where
\(a\in A\setminus B\), \(b\in B\setminus A\), and both new sets
are bases. We also call it a trade.

\begin{definition}\label{def:serial}
Let \(X\subseteq A\setminus B\) have size \(k\).
An \emph{endpoint} for \(X\) is a \(k\)-set \(Y\subseteq B\setminus A\)
such that \(A-X+Y\) and \(B-Y+X\) are bases. A \emph{serial symmetric
exchange} of \(X\) consists of an ordering \(x_1,\ldots,x_k\) of \(X\)
and distinct \(y_1,\ldots,y_k\) in \(B\setminus A\) for which, writing
\(X_t=\{x_1,\ldots,x_t\}\) and \(Y_t=\{y_1,\ldots,y_t\}\), both
\[
             A-X_t+Y_t \quad\text{and}\quad B-Y_t+X_t
\]
are bases for every \(1\le t\le k\). When \(X=A\setminus B\) we call
the sequence a \emph{full reversal}.
\end{definition}

The multiple exchange theorem guarantees an endpoint
\cite{Greene,OS}. The question of Greene and Magnanti \cite{GM} and
Kotlar and Ziv \cite[Conjecture~3.2]{KZ} asks whether some endpoint
can always be reached in \(k\) symmetric exchanges. See also \cite[Conjecture~1.3]{OS}.
The answer is yes for \(k\le2\) \cite{GM,KZ}, and for \(k=3\) in
binary matroids \cite{McG}.
Requiring exactly \(k\) exchanges is what makes the question delicate.
In \(k\) steps the number of
elements of \(X\) on the right must increase at every step, since all
\(k\) of them end on the right and each step moves at most one. To finish at
an endpoint, all \(k\) elements received on the left must also be
distinct original members of \(B\): none is returned and none repeats.
Thus the length requirement gives
exactly Definition~\ref{def:serial}.

A \emph{first partner} is a label in \(B\setminus A\) that can be
exchanged initially with some element of \(X\). A \emph{final partner}
is one that lies in some endpoint for \(X\), regardless of reachability.
We say that \(X\) has \emph{separation} if these two sets are disjoint.
Separation prevents a serial exchange, since its first partner would
stay until the end. We call the absence of any serial exchange of \(X\)
a \emph{failure}.
Separation cannot occur for \(k\le3\), and it needs \(|A\setminus B|\ge k+3\)
in every matroid (Proposition~\ref{prop:rank}). So the first question
is over which fields it occurs at all.

\subsection{Results}
For a field \(\K\) and \(k\ge1\), let \(\sigma_{\K}(k)\) be the least
value of \(r=|A\setminus B|\) for which separation occurs in a matroid
representable over \(\K\), with value \(\infty\) if none exists.
Contracting \(A\cap B\) preserves the tests for first and final partners,
so this is also the least possible rank.

\begin{theorem}\label{th:characteristic}
The number \(\sigma_{\K}(k)\) is finite exactly when \(\K\) has positive
characteristic \(p\), \(p\mid k\) and \(k\ge 2p\). In these cases
\[
 \sigma_{\K}(k)=
 \begin{cases}
 k+4 & \text{if } p=2,\ k=4\text{ and }\K\text{ contains no copy of }\FF_4,\\
 k+4 & \text{if } k=6\text{ and }\K=\FF_2,\\
 k+3 & \text{otherwise.}
 \end{cases}
\]
Every larger difference size is possible as well.
\end{theorem}

For example, separation at size four requires rank seven over
\(\FF_4\) and rank eight over \(\FF_8\). At size six, rank nine suffices
over either field. In characteristic zero some first partner always
belongs to an endpoint. This fact alone gives no ordering of the
remaining exchanges.

The lower bound \(r\ge k+3\) holds in all finite matroids
(Proposition~\ref{prop:rank}). Over a field, a first partner excluded
from every endpoint splits a matrix identity into two smaller identities.
To see where the field enters, write one basis in the coordinates of the
other, with the \(k\) prescribed columns first. Each possible partner
then contributes a pair of column vectors \(u,v\), and the rank-one
matrices \(uv^\T\) sum to \(I_k\) (Section~\ref{sec:fields}).
The excluded partner forces a partition of the other partners into two
parts. The matrices of one part map a subspace \(P\) of dimension \(h\)
into itself, and those of the other part vanish on \(P\).
Under separation, every matrix in this sum has trace zero.
Hence the identity on \(P\) and the identity on the quotient by \(P\)
are sums of traceless matrices. Their
traces account for divisibility: taking them gives
\(h\cdot1_{\K}=0\) and \((k-h)\cdot1_{\K}=0\).
At equality in the rank bound, the two parts determine all endpoints
and there is just one first partner. The endpoints are obtained by
dropping one label from each part.
We use this structure in both directions, constructing
examples from projections with zero diagonal and proving the two
exceptional lower bounds. No enumeration enters Theorem~\ref{th:characteristic}.

For four prescribed elements we also measure the cost of going around
the obstruction. From here on a path is a sequence of trades, each of
which leaves two bases, and its length is the number of trades.

\begin{theorem}[Computer-assisted]\label{th:distance}
Let \(X\) have size four in a binary matroid. Failure is equivalent to
separation. In a failure the minimum number of symmetric exchanges to
reach some endpoint is five. Every specified endpoint can be reached
in at most six exchanges. Both upper bounds hold with \(A\setminus X\)
kept in place throughout. Both are sharp even without this restriction.
\end{theorem}

Here and below reaching \(Y\) means reaching the pair
\((A-X+Y,B-Y+X)\). A longer path may trade a label more than once.
The assertion about a specified endpoint assumes failure for \(X\)
with the choice of partner set free.
So failure costs one extra trade, and demanding a particular endpoint
can cost one more.
Section~\ref{app:binary} proves the equivalence. It describes
the six possible families of partner types in a failure.
Section~\ref{sec:targets} gives an exact test
for five versus six trades when \(A\setminus X\) stays in place: with
these labels fixed, the endpoint alone decides.
Without this restriction the distance also depends on the
unprescribed columns. Section~\ref{sec:completion}
shows how changing the basis of the unmarked span can change the
unrestricted distance while preserving every test with those labels fixed.
It also classifies the paired data at minimum binary rank. For every
endpoint, some completion of the same paired data makes it reachable in
five trades.

The classification has two consequences for prescribed sets that do not
fail. Every prescribed four-set admits a serial symmetric exchange in a
binary matroid that is also representable over a field of
characteristic different from two (Corollary~\ref{cor:regular}).
For regular matroids this also follows from the full reversal proved by
Bérczi, Mátravölgyi and Schwarcz \cite{BMS}; the classification gives
an independent proof. In a binary matroid with \(|A\setminus B|\ge4\),
every prescribed triple lies in a four-set that admits a serial
symmetric exchange, and the order of the enlarged set is free
(Corollary~\ref{cor:triple}). Both results are computer-assisted.

\subsection{Related work and scope}
Greene and Magnanti \cite{GM} and Kotlar and Ziv \cite{KZ} treated
prescribed pairs. For triples, McGuinness \cite{McG} proved that every
prescribed triple in a binary matroid has a serial symmetric exchange,
and a proof for every matroid is given in the unpublished notes of
Mira \cite{MiraTriple}. Kotlar \cite{Kotlar} proved that any two bases
have three elements that can be exchanged serially; there the three
elements are not prescribed. Given the triple theorem, no prescribed
set of size at most three fails, so the first failing size is four.

Failures at size four follow from Theorem~\ref{th:characteristic},
and Section~\ref{sec:four} displays a binary one. They exist at every
larger size too: adding an independent rank-one summand and
prescribing its element of \(A\) preserves a failure, as noted at the
end of this subsection. The first examples are Mira's: a binary one in
rank eight and one over \(\FF_4\) in rank seven \cite{MiraFour}. Both
separate first and final partners.
The examples show that general four-element failure is possible in rank
seven and binary failure in rank eight. The binary minimum is eight:
Section~\ref{app:binary} excludes lower-rank binary failures, as does the
binary cut result in \cite{MiraBinary}. For general matroids,
\cite{MiraPair} reports a rank-six exclusion based on a finite search of
support arrays. The exclusion also requires reducing every potential
counterexample to an array allowed in that search. We do not use the
general minimum for failure here. The rank-seven minimum for
\emph{separation} at size four over \(\FF_4\) follows independently from
Proposition~\ref{prop:rank} and the construction in Section~\ref{sec:small}.
All five notes of Mira are unpublished manuscripts in a public
repository, pinned by revision in the bibliography.
We use
the four-element construction over \(\FF_4\) explicitly in
Section~\ref{sec:small}. The paired matrix description below also
occurs in Mira's same-field rank reduction \cite{MiraFinite}, which
brings an instance over a fixed field to rank at most \(k^2\).
McGuinness \cite{McG} had obtained a reduction of this kind for
matroids representable over \(\mathrm{GF}(q)\), with bound
\((k+2)q^{2k}\).

We include a second binary example of rank eight in
Section~\ref{sec:four}, to compare paths of different lengths. It has
a full reversal. Section~\ref{sec:completion} shows that its paired
data and Mira's lie in two of the three classes that occur at that
rank.

Theorem~\ref{th:characteristic} determines the possible sizes and least rank
of \emph{separation} over each field. For example, adding an independent
rank-one summand and prescribing its left element preserves a failure
but introduces a partner that is both first and final. The equivalence
in Theorem~\ref{th:distance} therefore needs its hypotheses.

Gabow's full reversal question \cite{Gabow} allows the whole order
to be chosen. It is settled for regular matroids \cite{BMS}, with a
polynomial-time algorithm for the exchange sequence.
Oki and Schwarcz \cite[Theorem~1.8]{OS} show that some
endpoint is reachable without a length bound in characteristic zero
or characteristic greater than \(k\). Our path bounds concern the
binary case \(k=4\), including the cost of prescribing the endpoint.

Sections~\ref{sec:partners} to~\ref{sec:small} prove
Theorem~\ref{th:characteristic}. Sections~\ref{sec:four}
to~\ref{sec:completion} prove Theorem~\ref{th:distance} and examine
how far its bounds depend on the input, and
Section~\ref{sec:computations} describes the computations. We begin
with what an excluded first partner forces in an arbitrary matroid.

\section{A partition forced by an excluded partner}\label{sec:partners}

We first work without any representation. The idea is to replace \(M\)
by two matroids on one ground set. A single subset of that ground set
records what has moved, and the two matroids decide whether the
resulting state is legal. The same two matroids describe the initial
trades, the endpoints and the intermediate states in which
\(A\setminus X\) stays put.

\subsection{Two matroids on the same set}

We recall the matroid notions we use; all are standard \cite{Oxley}.
The rank of a set is the size of a largest independent subset. The
\emph{closure} \(\cl(Z)\) of a set \(Z\) consists of the elements whose
addition does not increase the rank. We then also say that \(Z\)
\emph{spans} these elements. A \emph{flat} is a set equal to its
closure. A \emph{hyperplane} is a maximal proper flat. A \emph{circuit}
is a minimal dependent set, and a \emph{cocircuit} is the complement of
a hyperplane. A \emph{loop} has rank zero. Two distinct nonloops are
\emph{parallel} when their pair has rank one.

Three operations build new matroids from \(M\). The restriction
\(M|S\) to a subset \(S\) keeps \(S\) as ground set and keeps the
independent sets contained in \(S\); one deletes the other elements. In
the contraction \(M/C\) by an independent set \(C\), the ground set is
the complement of \(C\), and a set of remaining elements is independent
precisely when it is independent together with \(C\) in \(M\). The dual
\(M^*\) has the same ground set as \(M\), and its bases are the
complements of the bases of \(M\).

Now let \(A\) and \(B\) be bases of \(M\) with \(X\subseteq A\setminus B\)
and \(k=|X|>0\). We call \(A\), and each basis it becomes, the left
basis, and we call \(B\) and its successors the right basis. A
\emph{state} is a pair of current bases, and a trade or a state is
\emph{legal} when the two sets involved are bases. Two
elements that lie in both bases never move, because a symmetric
exchange moves an element that belongs to one basis but not the other.
For the same reason no element outside \(A\cup B\) can ever enter a
basis. We may therefore contract the common part \(A\cap B\) and
restrict to the union of the two remaining bases. Every sequence in
the smaller matroid lifts by putting the common elements back on both
sides. Thus we may assume that \(A,B\) are disjoint, that \(M\) has
ground set \(A\cup B\), and that \(r=|A|=|B|\). Set \(C=A\setminus X\)
and \(E=X\cup B\). The two rank-\(k\) matroids we need on \(E\) are
\begin{equation}\label{eq:two}
                 N_1=M/C,\qquad N_2=(M|E)^* .
\end{equation}

Here is why they suffice. As long as \(C\) stays in the left basis, a
legal state is determined by a \(k\)-subset \(T\) of \(E\). The left
basis is \(C\cup T\). The right basis is \(E\setminus T\), because the
two bases are disjoint and their union is \(C\cup E\). By the
definitions of contraction, restriction and dual, \(C\cup T\) is a
basis of \(M\) exactly when \(T\) is a basis of \(N_1\), and
\(E\setminus T\) is a basis of \(M\) exactly when \(T\) is a basis of
\(N_2\). So the state is legal exactly when \(T\) is a basis of both
\(N_1\) and \(N_2\). At the start \(T=X\). Endpoints are common bases
contained in \(B\).

Write \(r_s,\cl_s\) for rank and closure in \(N_s\), where \(s=1,2\).
For each \(d\in B\) define its two \emph{supports} by
\[
        S_s(d)=\{x\in X:X-x+d\text{ is a basis of }N_s\}.
\]
The support is read off a circuit. If \(d\) is not a loop of \(N_s\),
then \(X\cup\{d\}\) contains a unique circuit, namely \(S_s(d)\cup\{d\}\).
For a loop the circuit is \(\{d\}\) and the support is empty. Hence a
subset of \(X\) spans \(d\) precisely when it contains \(S_s(d)\).
Parallel nonloops in \(B\) have the same support in that matroid,
because each can take the place of the other in any basis. By
\eqref{eq:two}, the elements that \(d\) can replace initially are
exactly \(S_1(d)\cap S_2(d)\).

\begin{lemma}\label{lem:cover}
A hyperplane of \(N_1\) and a hyperplane of \(N_2\) cannot have union
\(E\setminus\{e\}\) for any single element \(e\).
\end{lemma}
\begin{proof}
Let \(H_1,H_2\) be the two hyperplanes and suppose
\(H_1\cup H_2=E\setminus\{e\}\). Their complements in \(E\) are
cocircuits, and they meet exactly in \(e\).
The first complement, \(E\setminus H_1\), is a cocircuit of \(M\)
avoiding \(C\). Indeed, the dual of a contraction is a restriction of
the dual: \((M/C)^*\) is \(M^*\) restricted to the complement of \(C\).
Restriction preserves independence, so the cocircuits of \(M/C\) are
the cocircuits of \(M\) disjoint from \(C\).
The second complement, \(E\setminus H_2\), is a circuit of \(M|E\),
hence a circuit of \(M\), again because restriction preserves
independence.
So a circuit of \(M\) meets a cocircuit of \(M\) in exactly one
element. This is impossible. The hyperplane complementary to the
cocircuit contains all the other elements of the circuit. In a circuit
each element lies in the closure of the rest, so this hyperplane spans
\(e\), and being closed it contains \(e\).
\end{proof}

We will use the ordinary symmetric exchange property also at later
stages, for the two bases current at that time. The last argument
gives it. For completeness, let \(a\in A\setminus B\). The set
\(B\cup\{a\}\) contains a unique circuit through \(a\). The complement
of the hyperplane \(\cl_M(A-a)\) is a cocircuit, and it contains \(a\)
because \(a\notin\cl_M(A-a)\). The circuit and the cocircuit cannot
meet in \(a\) alone, by the proof of Lemma~\ref{lem:cover}. So some
second element \(b\) of the circuit lies outside \(\cl_M(A-a)\). Then
\(b\in B\setminus A\). The set \(A-a+b\) is independent and has \(r\)
elements, and \(B-b+a\) is a basis because \(b\) lies on the circuit
through \(a\). Hence \(a\swap b\) is legal.

\subsection{What an excluded partner forces}

We now fix a first partner that no endpoint contains and see what the
two matroids must then look like.

\begin{lemma}\label{lem:partition}
Suppose \(d\) is a first partner and is not final.
There is a partition \(B\setminus\{d\}=L\dd R\) such that
\begin{equation}
  r_1(L)+r_2(R)=k,\qquad d\in\cl_1(L)\cap\cl_2(R). \label{eq:tight}
\end{equation}
Both ranks are positive. For every endpoint \(Y\) we have
\(|Y\cap L|=r_1(L)\) and \(|Y\cap R|=r_2(R)\).
\end{lemma}
\begin{proof}
Since \(d\) can move first, some \(X-x+d\) is a basis of both
matroids. So \(d\) is a nonloop of \(N_1\) and of \(N_2\). Contract
\(d\) in each and restrict to \(B\setminus\{d\}\). Write \(r_s'\) for
rank in the resulting matroid. A common independent set \(T\) of size
\(k-1\) would make \(T+d\) a common basis contained in \(B\), that is,
an endpoint containing \(d\). Since \(d\) is not final, no such \(T\)
exists.
By Edmonds' matroid intersection theorem
\cite{Edmonds}, the maximum size of a common independent set equals
the minimum, over partitions \(L\dd R\) of the ground set, of
\(r_1'(L)+r_2'(R)\). That minimum is therefore at most \(k-2\).
Because \(d\) is a nonloop, \(r_s'(Z)=r_s(Z+d)-1\) for every
\(Z\subseteq B\setminus\{d\}\). Hence some partition satisfies
\[
     \bigl(r_1(L+d)-1\bigr)+\bigl(r_2(R+d)-1\bigr)\le k-2 .
\]
Choose any endpoint \(Y\), which exists by multiple exchange \cite{Greene}.
Since \(d\notin Y\), we have
\[
 k=|Y\cap L|+|Y\cap R|\le r_1(L)+r_2(R)
 \le r_1(L+d)+r_2(R+d)\le k .
\]
The first inequality holds because \(Y\) is independent in both
matroids, the second because adding an element cannot lower a rank,
and the third is the previous display.
All inequalities are equalities. In particular, adding \(d\) changes
neither rank, which is the second assertion in \eqref{eq:tight}. Both
ranks are positive, since \(L+d\) and \(R+d\) contain the nonloop
\(d\). As \(Y\) was arbitrary, the last assertion holds for every
endpoint.
\end{proof}

\begin{lemma}\label{lem:replacement}
Suppose \(d\) is a first partner. If it is not final and one of the
ranks in Lemma~\ref{lem:partition} equals one, some partner \(b\) is both
first and final and satisfies \(S_s(b)=S_s(d)\) for at least one \(s\).
In particular, for \(k=3\) every first partner has such a replacement,
allowing \(b=d\).
\end{lemma}
\begin{proof}
Interchange the two matroids and the two parts if necessary so that
\(r_1(L)=1\); the hypotheses and the claim do not change. Take an
endpoint \(Y\) and let \(b\) be its unique member in \(L\). Both \(b,d\)
lie in the rank-one set \(L+d\), and neither is a loop, so they are
parallel in \(N_1\). Thus \(S_1(b)=S_1(d)\).
In \(N_2\), the set \(H=\cl_2(R)\) is a hyperplane containing \(d\),
because \(r_2(R)=k-1\) and \(d\in\cl_2(R)\).
It excludes \(b\). Indeed \(Y\cap R\) spans \(R\), so
\(H=\cl_2(Y\cap R)\), and \(b\in H\) would make \(Y\) dependent.
Choose \(x\in S_2(b)\) outside \(H\). Such an \(x\) exists because
\(S_2(b)\) spans \(b\) in \(N_2\), whereas \(H\) is closed and misses
\(b\).

We show that \(x\) also lies in \(S_1(b)=S_1(d)\). If
\(x\notin S_1(d)\), then \(X-x+d\) is dependent, so the hyperplane
\(\cl_1(X-x)\) contains
\(d\). It therefore contains all of \(L\), since \(L+d\) has rank one
and \(d\) is a nonloop. Together with \(H\), which contains \(R\) and
\(d\), it covers \((X-x)\cup L\cup R\cup\{d\}\), which is exactly
\(E\setminus\{x\}\). Lemma~\ref{lem:cover} forbids this.
Hence \(x\in S_1(b)\) as well. Then \(X-x+b\) is a basis of both
matroids and \(b\) is a first partner. It is final because it lies in
\(Y\).
For \(k=3\) the two positive ranks sum to three, so one of them is
one. If \(d\) was already final, take \(b=d\).
\end{proof}

\subsection{A rank bound for arbitrary matroids}\label{sec:rank}

Before using coordinates, we record how much room the obstruction
requires. This bound does not assume representability.

\begin{proposition}\label{prop:rank}
If the first and final partners of a nonempty \(k\)-set are disjoint,
then \(k\ge4\) and \(|A\setminus B|\ge k+3\).
\end{proposition}
\begin{proof}
Work with disjoint bases as in Section~\ref{sec:partners}. Fix a
first partner \(d\), an endpoint \(Y\), and the partition \(L,R\) of
Lemma~\ref{lem:partition}; it applies because \(d\), being first, is
not final. Write \(h=r_1(L)\), so \(r_2(R)=k-h\).
Both ranks are at least two. Otherwise
Lemma~\ref{lem:replacement} would give a partner that is both first
and final.

We show \(|L|\ge h+1\). Suppose \(|L|=h\). Then \(Y\cap L\) has \(h\)
elements by Lemma~\ref{lem:partition}, so \(L\subseteq Y\). Pick
\(b\in L\). The set \(Y-b\) is independent of size \(k-1\), so
\(H=\cl_2(Y-b)\) is a hyperplane of \(N_2\).
It contains \(R\), since \(Y\cap R\) spans \(R\) in \(N_2\).
It also contains \(d\), and \(L-b\), so the
only member of \(B\) outside it is \(b\).
Put \(Z=X\setminus H\). We claim that \(Z\subseteq S_1(b)\).
Indeed, let \(x\in Z\setminus S_1(b)\). Then \(b\in\cl_1(X-x)\), so
\(\cl_1(X-x)\) is a hyperplane of \(N_1\) containing \(b\).
Its union with \(H\) contains \(X-x\) and \(b\), as well as \(L-b\),
\(R\) and \(d\). That is all of \(E\setminus\{x\}\), contrary to
Lemma~\ref{lem:cover}.
Since \(b\notin H\) and \(S_2(b)\) spans \(b\) in \(N_2\), some element of
\(S_2(b)\) belongs to \(Z\). That element also belongs to \(S_1(b)\).
So \(X-x+b\) is a basis of both matroids, and the final partner \(b\)
can move first. This contradicts the disjointness of the two kinds of
partner. We obtain \(|L|\ge h+1\), and by symmetry
\(|R|\ge k-h+1\). Adding \(d\) proves the bound.
Finally \(h\ge2\) and \(k-h\ge2\) give \(k\ge4\).
\end{proof}

\section{What the field permits}\label{sec:fields}

We now assume representability over a field \(\K\). Contracting common
elements amounts to taking a quotient by the span of the corresponding
vectors, so the reduction of Section~\ref{sec:partners} stays inside
matroids represented over \(\K\), and we again take
disjoint bases of size \(r\). Use \(B\) as the coordinate basis. Let
\(A\) also denote the matrix of the other basis in these coordinates,
and put the \(k\) prescribed columns first. We write \(a_j\) for the
\(j\)-th element of the basis \(A\), represented by column \(j\), and
\(b_i\) for the \(i\)-th element of \(B\), represented by the \(i\)-th
unit column. Thus \(X=\{a_1,\ldots,a_k\}\). Write \([k]=\{1,\ldots,k\}\).

\subsection{An identity with one term for each partner}

We use the paired matrices of \cite{MiraFinite,MiraFour}, with the
coordinate basis on the right. Let \(U\) consist of the first \(k\) rows of \(A^{-1}\) and let \(V\)
be the transpose of the first \(k\) columns of \(A\). Both matrices
have \(k\) rows and \(r\) columns. Their columns \(u_i,v_i\) satisfy
\begin{equation}\label{eq:identity}
          I_k=UV^\T=\sum_{i=1}^{r}u_i v_i^\T .
\end{equation}
This is the upper left \(k\times k\) block of \(A^{-1}A=I_r\). The two
columns indexed by \(i\) both come from coordinate \(i\). The vector
\(v_i\) lists the entries of the \(k\) prescribed columns in row \(i\).
The vector \(u_i\) gives the first \(k\) coordinates of \(b_i\) in the
basis \(A\). Here the term \(u_i v_i^\T\) maps \(w\) to \(u_i(v_i^\T w)\).
For \(J\subseteq[k]\) and \(D\subseteq[r]\) of the same size, consider
the state in which the elements \(a_j\) with \(j\in J\) have left the
left basis and the elements \(b_i\) with \(i\in D\) have taken their
place. Write \(U[J,D]\) for the submatrix with rows \(J\) and columns
\(D\). The state is legal exactly when
\begin{equation}\label{eq:minors}
          \det U[J,D]\ne0 \quad\text{and}\quad \det V[J,D]\ne0 .
\end{equation}
To see this, expand along the retained unit columns.
For the left basis, work in \(A\)-coordinates, where the retained
\(a_j\) are unit columns; the determinant is \(\pm\det U[J,D]\).
For the right basis, work in \(B\)-coordinates, where the retained
\(b_i\) are unit columns; what remains of the columns \(a_j\),
\(j\in J\), is the transpose of \(V[J,D]\).
Equivalently, the two matroids in \eqref{eq:two} are represented by
\([I_k\mid U]\) and \([I_k\mid V]\), with columns indexed by
\(a_1,\ldots,a_k,b_1,\ldots,b_r\).
For the first, apply \(A^{-1}\) and keep the first \(k\) coordinates,
which quotients out the span of the contracted elements.
For the second, \(M|E\) is represented by \([V^\T\mid I_r]\), and the
kernel of this matrix is spanned by the vectors \((e_j,-a_j)\),
\(j\in[k]\). Transposing gives \([I_k\mid-V]\) for the dual. Changing
column signs in a dual representation does not affect independence.

The case \(J=\{j\}\), \(D=\{i\}\) of \eqref{eq:minors} is the
one-element test: \(a_j\) and
\(b_i\) can be exchanged exactly when \(u_i(j)v_i(j)\ne0\). Call the
\emph{support} of a vector the set of its nonzero coordinates, and say
that the supports of \(u,v\) are \emph{disjoint} if \(u(j)v(j)=0\) for
all \(j\). Thus \(b_i\) is a first partner exactly when the supports of
\(u_i,v_i\) meet. A term \(uv^\T\) with disjoint factor supports has
zero diagonal.

A serial exchange is now a chain of legal states \((J,D)\), starting
with two empty sets and adding one index to each set at each step
until \(J=[k]\). Conversely, every decomposition \eqref{eq:identity}
comes from an instance, meaning a pair of bases with a prescribed set.
Take \(B=I_r\) and use \(V^\T\) as the first
\(k\) columns of \(A\). Append any basis of \(\ker U\), which has \(r-k\)
vectors because \(U\) has rank \(k\). The identity
makes these \(r\) columns independent: a combination \(V^\T c\) of the
first \(k\) columns that lay in \(\ker U\) would satisfy \(0=UV^\T c=c\).
The identity also gives \(UA=[I_k\mid0]\).
Distinct labels are used even if two vectors coincide.

In particular one can enlarge \(r\) by appending zero column pairs
and realizing the new identity. Each added label fails both minor
tests whenever selected, so it is neither a first partner nor a final
partner and the separation is unchanged. Mira \cite{MiraFinite} uses a
spanning subset of the outer products to reduce a representable
failure to rank at most \(k^2\) over the same field.

\subsection{The partition and the trace}

The \emph{trace} of a square matrix is the sum of its diagonal entries.
The trace of \(u_iv_i^\T\) is \(v_i^\T u_i\).
\begin{lemma}\label{lem:annihilator}
Let \(d\) be a first partner that is not final, identifying labels
with indices in \([r]\). Take \(L,R\) as in Lemma~\ref{lem:partition}.
Set \(P=\Span\{u_i:i\in L\}\) and \(Q=\Span\{v_i:i\in R\}\).
Then \(P=Q^\perp\), where \(Q^\perp\) is the set of vectors annihilated
by every \(v^\T\) with \(v\in Q\). In particular \(v_d^\T u_d=0\).
\end{lemma}
\begin{proof}
In the two representations, \(r_1(L)\) is \(\dim P\) and \(r_2(R)\) is
\(\dim Q\). So \eqref{eq:tight} gives \(u_d\in P\), \(v_d\in Q\) and
\(\dim P+\dim Q=k\).
Apply \eqref{eq:identity} to \(w\in Q^\perp\).
The terms in \(R\) and the term indexed by \(d\) vanish, since their
scalar factors \(v_i^\T w\) are zero. What remains
expresses \(w\) as a linear combination of the \(u_i\) with \(i\in L\).
Thus \(Q^\perp\subseteq P\). The two spaces have the same dimension
\(k-\dim Q\), so they are equal. In particular \(u_d\in Q^\perp\) and
\(v_d\in Q\), which gives \(v_d^\T u_d=0\).
\end{proof}

\begin{proof}[Proof of the divisibility conditions in Theorem~\ref{th:characteristic}]
Assume separation and consider a term of \eqref{eq:identity}.
If its label is a first
partner, it is not final, and its trace is zero by
Lemma~\ref{lem:annihilator}. If its label is not a first partner, the
supports of \(u_i,v_i\) are disjoint by the one-element test, and the
term has zero diagonal.
Thus \emph{all} terms have trace zero.

One first partner exists by symmetric exchange; call it \(d\), and
take its partition \(L,R\). By separation \(d\) is not final. Write
\(h=\dim P\), so \(0<h<k\). Call a term an \(L\)-term if its index
lies in \(L\), and an \(R\)-term if its index lies in \(R\).
Every term preserves \(P\). Indeed, the \(L\)-terms map into \(P\), the
\(R\)-terms vanish on \(P\) because \(Q=P^\perp\), and the \(d\)-term
has both properties.
So the identity on \(P\) is the sum of the \(L\)-terms restricted to
\(P\), and the identity on the quotient \(\K^k/P\) is the sum of the
\(R\)-terms induced on the quotient. Each of these maps has trace
zero. In a basis beginning with a
basis of \(P\), each matrix is block triangular. For an \(L\)-term its
trace on \(P\) is its full trace, and for an \(R\)-term its trace on
the quotient is its full trace.

Taking traces of the two induced identities gives
\(h\cdot1_{\K}=0\) and \((k-h)\cdot1_{\K}=0\).
In characteristic zero this is impossible, since \(h\) and \(k-h\) are
positive integers. In positive characteristic \(p\), a prime, \(p\)
divides both positive integers.
In particular \(p\mid k\) and \(k\ge2p\).

\end{proof}

There is also a direct check of the trace-zero assertion for an
excluded label \(d\), meaning a first partner in no endpoint. Let
\(t\in\K\) and replace the summand of \(d\) in \eqref{eq:identity}
by \((1+t)u_dv_d^\T\). The new matrix equals \(I_k+t\,u_dv_d^\T\). By
Cauchy--Binet the determinant is independent
of \(t\). Indeed, it is a sum over \(k\)-subsets \(D\) of products of
two minors, and each term involving \(d\) contains a vanishing minor
from \eqref{eq:minors}, because \(D\) is then not an endpoint. But
\(\det(I_k+t u_dv_d^\T)=1+t v_d^\T u_d\), as one sees in a basis whose
first vector is \(u_d\), giving the same conclusion.

The trace argument concerns separation. In characteristic zero it
guarantees that some first partner belongs to an endpoint. The trace alone
does not ensure a chain of exactly \(k\) legal exchanges.

\section{Structure at the lower bound}\label{sec:equality}

Continue with the decomposition \eqref{eq:identity}. Perpendicular
spaces are taken for the ordinary bilinear pairing \(v^\T u\), even
when the field has characteristic two. Write \(\ones\) for an all-ones
column of the indicated length and put \(W=\ones\ones^\T\) in dimension
\(k\); thus \(W\) is the all-ones matrix, sending \(w\) to
\(\ones(\ones^\T w)\). A projection onto \(P\) is a linear map with
image \(P\) that fixes every vector of \(P\).

\begin{theorem}\label{th:rigid}
Suppose there is separation and \(r=k+3\). There is a unique first
partner \(d\). Take its partition \(L,R\) from Lemma~\ref{lem:partition}
and set \(P=\Span\{u_i:i\in L\}\), \(Q=P^\perp\),
\(h=\dim P\) and \(s=k-h\). Then \(|L|=h+1\) and \(|R|=s+1\).
The endpoints are exactly the sets obtained by omitting \(d\), one
member of \(L\) and one member of \(R\). In particular there are
\((h+1)(s+1)\) endpoints.

After an invertible diagonal change of coordinates we have
\(u_d=v_d=\ones\) and \(\ones\in P\cap Q\). In these coordinates
\begin{equation}\label{eq:projections}
 F=\sum_{i\in L} u_i v_i^\T,\qquad
 G=\sum_{i\in R} v_i u_i^\T=I_k-W-F^\T
\end{equation}
are projections onto \(P,Q\), respectively. Every summand in the
two displayed sums has zero diagonal.
\end{theorem}
\begin{proof}
The bounds on the two part sizes in Proposition~\ref{prop:rank}
must both be tight, because \(|L|+|R|+1=|B|=k+3\).

We first determine the endpoints. Let \(T=u_i v_i^\T\) with \(i\in L\).
Each such term \(T\) has trace zero by the proof in
Section~\ref{sec:fields}. Consequently \(T^2=(v_i^\T u_i)T=0\).
On \(P\), the terms in \(L\) sum to the identity.
After deleting any one term, indexed by \(i_0\), the remaining sum on
\(P\) is invertible, since \(I-T\) has inverse \(I+T\).
This sum factors through \(h\) coordinates. It sends \(w\in P\) to the
list \((v_i^\T w)_{i\in L\setminus\{i_0\}}\) and then to the
combination \(\sum_{i\in L\setminus\{i_0\}}(v_i^\T w)\,u_i\) of output
vectors.
Because the composite is invertible, the \(h\) output vectors form a
basis of \(P\), and the \(h\) functionals restricted to \(P\) form a
basis of the dual of \(P\). Equivalently, the corresponding
\(v_i\) form a basis modulo \(Q\), since \(P=Q^\perp\) is the dual of
\(\K^k/Q\).
Apply the same argument to the transposed identity on \(Q\) using
\(R\). Any \(s\) labels in \(R\) give a basis of \(Q\) on the \(v\)-side
and a basis modulo \(P\) on the \(u\)-side. Hence any \(h\) labels from
\(L\) and any \(s\) from \(R\) meet both determinant tests, so they
form an endpoint. Lemma~\ref{lem:partition}
gives the converse.

Every label other than \(d\) is now final. Separation forces all
its diagonal products to vanish. By \eqref{eq:identity},
\(u_d(j)v_d(j)=1\) for every coordinate \(j\), so \(d\) can replace
every member of \(X\). As every other label is final, \(d\) is the
only first partner.
Replacing \(u_i,v_i\) by \(D u_i,D^{-1}v_i\),
where \(D\) is diagonal with entries \(1/u_d(j)\), preserves the
identity and all zero versus nonzero minor tests. It gives the stated
normalization, with \(P,Q\) transformed accordingly; in particular
\(\ones=u_d\in P\) and \(\ones=v_d\in Q\).
The map \(F\) has image \(P\) and is the identity on \(P\), so it is a
projection onto \(P\). Since \(u_dv_d^\T=W\), the identity
\eqref{eq:identity} reads \(F+G+W=I_k\). So \(G=I_k-W-F^\T\) has image
\(Q\) and is the identity on \(Q\), a projection onto \(Q\).
Every summand in the two displayed sums has zero diagonal, as was just
proved for every label other than \(d\).
\end{proof}

The following converse explains how to construct examples.

\begin{lemma}\label{lem:make}
Let \(\dim P=h\), \(Q=P^\perp\), \(\dim Q=s\), with
\(\ones\in P\cap Q\). Choose a projection \(F\) onto \(P\) with zero
diagonal. Then \(G=I_k-W-F^\T\) is a projection onto \(Q\) with zero
diagonal. Suppose \(F\) is a sum of \(h+1\) outer products with first
factor in \(P\) and disjoint factor supports, and \(G\) a sum of
\(s+1\) such products with first factor in \(Q\). These data yield
separation in rank \(k+3\).
\end{lemma}
\begin{proof}
We check that \(G\) is a projection onto \(Q\) with zero diagonal.
For \(y\in Q\), \(Gy=y\). Indeed \(\ones^\T y=0\) because \(\ones\in P\),
so \(Wy=0\), and \(F^\T y=0\) because \(F\) maps into \(P\).
For \(x\in P\), \(G^\T x=x-Wx-Fx=0\), because \(\ones\in Q\) and
\(Fx=x\). So \(G\) maps into \(Q\). Its diagonal is zero by
definition.

Now write \(F=\sum_{i\in L}u_iv_i^\T\) with \(|L|=h+1\), and
\(G=\sum_{i\in R}v_iu_i^\T\) with \(|R|=s+1\), with disjoint factor
supports in every term.
Take these \(L,R\) as the parts, and add the pair \((\ones,\ones)\)
as \(d\).
They give \(F+G^\T+W=I_k\), a decomposition into \(k+3\) terms, which
is realizable by Section~\ref{sec:fields}.
Only \(d\) can start, because a label can start only where the
supports of its two vectors meet, and \(d\) can start everywhere.
Consider an endpoint. Its \(k\) vectors \(u_i\) are independent, so at
least \(s\) of them lie outside \(P\). Such vectors are available only
in \(R\), since the \(u_i\) in \(L\) and the vector \(u_d=\ones\) lie
in \(P\). Similarly the endpoint needs at least \(h\) vectors \(v_i\)
outside \(Q\), and these are available only in \(L\).
The two requirements use all \(k\) places. This leaves no place for
\(d\), which is therefore first but not final.
\end{proof}

\section{Constructing the two projections}\label{sec:construction}

We handle all odd characteristics and all even \(k\ge8\) in
characteristic two by one method. The first step controls the diagonal
of the projection as a whole. The second step makes the diagonal
vanish separately in each summand.

\begin{lemma}\label{lem:diagonal}
Let \(P\subseteq\K^k\) have dimension \(h\), with \(h\cdot1_{\K}=0\).
Suppose every diagonal matrix mapping \(P\) into itself is scalar.
Then there exists a projection onto \(P\) with zero diagonal.
\end{lemma}
\begin{proof}
For vectors \(u,v\), write \(u\circ v\) for their coordinatewise
product, and write \(\operatorname{diag}(z)\) for the diagonal matrix
with diagonal \(z\). Fix \(z\in\K^k\). For \(u\in P\) and
\(v\in P^\perp\), the scalar \(v^\T\operatorname{diag}(z)u\) is the sum
of the products \(z_ju_jv_j\). Hence a vector \(z\) is orthogonal
to all \(u\circ v\) with
\(u\in P,\ v\in P^\perp\) exactly when
\(v^\T\operatorname{diag}(z)u=0\) for all such \(u,v\), that is, when
\(\operatorname{diag}(z)\) maps \(P\) into \(P\): a vector orthogonal
to \(P^\perp\) lies in \(P\).
By hypothesis the matrix is then scalar, so \(z\) is a multiple of
\(\ones\). Conversely, multiples of \(\ones\) are orthogonal to all the
products because \(v^\T u=0\). Thus the products
span the hyperplane of vectors with coordinate sum zero, the
orthogonal complement of the line through \(\ones\).

Choose any projection \(F_0\) onto \(P\). Its trace is \(h\cdot1_{\K}=0\),
as is seen in a basis adapted to its image and kernel: the diagonal
has \(h\) ones and \(k-h\) zeros. So the diagonal of \(F_0\), read as a
vector, has coordinate sum zero.
Write its diagonal as a sum of the products above, absorbing
coefficients into the factors. Subtract the corresponding matrices
\(uv^\T\) from \(F_0\).
They map into \(P\) and kill \(P\), so the resulting map is still a
projection onto \(P\) and has zero diagonal.
\end{proof}

\begin{lemma}\label{lem:split}
Let the columns of a \(k\)-by-\(m\) matrix \(C\) span \(P\).
Suppose each row of \(C\) has exactly two nonzero entries, opposite
in sign. Every matrix \(F\) with image in \(P\) and zero diagonal is
a sum of \(m\) outer products with disjoint factor supports, using
the columns of \(C\) as first factors.
\end{lemma}
\begin{proof}
For each \(j\) solve \(Cx=Fe_j\), where \(e_j\) is the \(j\)-th unit
column. This is possible because \(Fe_j\) lies in \(P\).
The \(j\)-th entry of \(Fe_j\) is zero, so the
\(j\)-th row of the equation forces the two entries of \(x\) indexed by
its support to be equal.
Subtract their common value from every entry of \(x\). This preserves
the equation, because \(C\ones=0\), and it makes those two entries
zero.
Putting the adjusted solutions in the columns of \(Z\) gives \(F=CZ\)
with \(C_{ji}Z_{ij}=0\) for every \(i,j\).
Expand by columns of \(C\). If \(c_i\) is the \(i\)-th column of \(C\)
and \(z_i^\T\) the \(i\)-th row of \(Z\), then \(F=\sum_i c_iz_i^\T\).
Each first factor lies in \(P\), and \(c_i(j)z_i(j)=C_{ji}Z_{ij}=0\),
so the factor supports are
disjoint.
\end{proof}

In both cases below we construct matrices \(C,D\) of the form in
Lemma~\ref{lem:split} with \(h+1,s+1\) columns spanning \(P,Q\),
respectively. (Here \(C\) and \(D\) are matrices; the set
\(C=A\setminus X\) plays no role.) In each case
we verify \(\ones\in P\cap Q\) and the hypothesis on diagonal
matrices in Lemma~\ref{lem:diagonal}. Then take \(F\) from that lemma
and \(G\) from Lemma~\ref{lem:make}. Applying Lemma~\ref{lem:split}
to each projection gives the required rank.

\subsection{Odd characteristic}

Let \(p\) be odd, \(p\mid k\), \(k\ge 2p\), \(h=p\) and \(s=k-h\).
Make \(s+1\) paths with a common source and a common sink, otherwise
vertex disjoint. Give \(h-1\) paths length two and the remaining
\(s-h+2\) paths length one. Parallel edges are distinct. There are
\(k\) edges and \(h+1\) vertices. Index coordinates by edges. Denote
the length of path \(i\) by \(\ell_i\).

The matrix \(C\) has one row for each edge and one column for each
vertex. It acts on values assigned to vertices. On each edge
of path \(i\) it gives \(\ell_i\) times the value at the head minus
\(\ell_i\) times the value at the tail. Each row has exactly two
nonzero entries, opposite in sign.
Its kernel consists of the constant assignments.
Its image \(P\) consists exactly of the vectors
whose means along the paths are equal. Indeed, the sum on path \(i\)
divided by \(\ell_i\) telescopes to the difference between the terminal
values. Conversely, starting with value zero at the source, the edge
equations assign consistent values at the sink when these means agree.
As the kernel has dimension one, \(\dim P=h\).

The matrix \(D\) has one row for each edge and one column for each
path. Index the \(s+1\) variables of \(D\) cyclically by paths. On every
edge of path \(i\) its row is \((e_i-e_{i+1})^\T/\ell_i\). Again each
row has two nonzero entries of opposite sign, now because \(s+1\ge2\).
The image consists of vectors constant with value \(c_i\) on path
\(i\), where \(\sum_i\ell_i c_i=0\). Indeed the differences telescope,
and the kernel is one-dimensional. This space has dimension \(s\)
and is orthogonal to \(P\), so it is \(Q\).
Both spaces contain \(\ones\), using \(p\mid k\) for \(Q\).

Finally let a diagonal matrix preserve \(P\). Apply it to the vector
\((1,-1)\) on a single length-two path, zero elsewhere. This vector
lies in \(P\), since all its means vanish. The
mean on that path must remain zero, so the two diagonal entries
are equal. The image of \(\ones\) now shows that the values agree
across all paths. So the matrix is scalar. Since \(h=p\), all
hypotheses hold.

\subsection{Characteristic two and even size at least eight}

Put \(h=4\) and \(s=k-4\). Split the coordinates into groups indexed by
\((i,j)\), where \(1\le i\le3\) and \(j=0,1\), of sizes
\[
 \begin{array}{c|cc}
 i & j=0 & j=1\\ \hline
 1& k-6&2\\
 2&1&1\\
 3&1&1
 \end{array}
\]
The sizes add up to \(k\), and \(k-6>0\) because \(k\ge8\).
Use five variables \(\alpha_0,\alpha_1,\beta_1,\beta_2,\beta_3\).
The matrix \(C\) has one row for each coordinate and one column for
each variable. Each row of \(C\) in group \((i,j)\) takes the value
\(\alpha_j+\beta_i\): it has ones in the columns of \(\alpha_j\) and
\(\beta_i\) and zeros elsewhere.
Since the characteristic is two, the nonzero
entries are opposite. The image \(P\) has dimension four.
Its vectors are constant on each group, with the sum of the two group
values independent of \(i\). A vector belongs to \(Q=P^\perp\) precisely when
its sums within the two groups for \(i\) are equal, say to \(z_i\),
and \(z_1+z_2+z_3=0\). In particular \(\ones\in P\cap Q\), as the
three sums for \(\ones\) are \(0,1,1\), using that \(k\) is even.

The matrix \(D\) describes a second graph. Take three vertices indexed
cyclically by \(i\). For each group
\((i,j)\) make a path from \(i\) to \(i+1\) of length equal to its size,
using fresh internal vertices. There are \(3+(k-6)=s+1\) vertices.
The matrix \(D\) has one row for each edge and one column for each
vertex. Let \(D\) take vertex values to differences on edges. On each
edge the row has a one for the head and a one for the tail, so it has
two nonzero entries.
The two paths from \(i\) give the same sum, and the three differences
around the cycle sum to zero. Hence the image lies in \(Q\). The graph is
connected, so the kernel consists of constants and the rank is \(s\).
So the image is \(Q\).

Finally a diagonal matrix preserving \(P\) has constant entries within
each group, by applying it to \(\ones\), whose image is the diagonal
itself. Apply it to the indicator of the two groups for a single
\(i\); this vector lies in \(P\). The two values for that \(i\)
must be equal, since the sum at the other indices is zero. Apply it
to the indicator of the groups with \(j=0\) to see that these common
values are equal across all three indices. So the matrix is again scalar.
This finishes the construction.

\section{Sizes four and six in characteristic two}\label{sec:small}

We now assume \(\operatorname{char}\K=2\).
In the characteristic-two part of the preceding construction both
dimensions are at least four. At sizes four and six one dimension is
forced to be two, and the
field itself matters.

\subsection{What a two-dimensional part forces}

\begin{lemma}\label{lem:twolevel}
Suppose \(k\in\{4,6\}\) and separation occurs at \(r=k+3\).
Then \(\K\ne\FF_2\). If \(k=4\), the field contains a copy of
\(\FF_4\).
\end{lemma}
\begin{proof}
Use Theorem~\ref{th:rigid}. Both dimensions are positive and even, by
the proof in Section~\ref{sec:fields}, and their sum is four or six.
So one of them is two. Transposing the identity
\eqref{eq:projections} interchanges the parts and the two spaces, so
we may take \(h=2\). Write \(P=\Span\{\ones,z\}\). The entries of \(z\)
sum to zero since \(\ones\in Q\).

There must be at least three distinct entries in \(z\).
Indeed, suppose \(z\) takes only two values, \(a\) and \(b\). Let
\(\ones_A\) be the indicator of its \(a\)-level set. Since
\(\ones=\ones_A+(\ones-\ones_A)\) and
\(z=a\ones_A+b(\ones-\ones_A)\) with \(a\ne b\), the vector
\(\ones_A\) lies in \(P\). Every vector of \(P\) is constant on \(A\).
Consider the principal submatrix of \(F\) with rows and columns in
\(A\). It has image in the constant vectors. It fixes the all-ones
vector of that level, because \(F\ones_A=\ones_A\).
It is a rank-one projection, and such a map has trace one, contrary
to zero diagonal.
This excludes \(\FF_2\). Over \(\FF_2\) the entries of \(z\) are zero
and one, their sum is zero, and \(z\ne0\), so exactly two values occur.

Now take \(k=4\). A repeated entry would force the other two entries
to agree by the sum condition. Thus all four entries are distinct.
Also \(z^\T z=(\sum_j z_j)^2=0\), so \(P=Q\): the space \(P\) lies in
its own orthogonal complement and has the same dimension.
Every nonzero member of \(P\) has at most one zero coordinate.
By the endpoint description in Theorem~\ref{th:rigid}, any two labels
of \(L\) give a basis of \(P\) among their vectors \(u_i\). So in
each of the three terms of \(F\), both factors are nonzero.
Their supports are disjoint.
Since the first factor has at least three nonzero entries, the
second factor has support of size one.
So each column of \(F\) is zero outside the three positions carrying
the second factors. It follows that \(F\) has a zero column.
The same holds for \(G\). If column \(i\) of \(F\) and column \(j\) of
\(G\) vanish, then the \((j,i)\) entry of \(F+G^\T=I_4-W\) is zero.
Off the diagonal this entry is one, so \(i=j\).

Make this common column the first. By translating and scaling \(z\)
we can write \(z=(0,1,t,1+t)^\T\) with \(t\ne0,1\); these operations
preserve \(P\).
For \(j>1\), \(Fe_j\) lies in \(P\) and has \(j\)-th entry zero. It
has first entry one, because the first row of \(G^\T\) vanishes and
\(F+G^\T=I_4-W\). Thus \(Fe_j=\ones+z/z_j\).
The first column of \(F\) vanishes, and \(F\ones=\ones\) since \(F\) is
a projection. Summing the columns therefore gives
\[
 1+\frac1t+\frac1{1+t}=0,\qquad\text{or}\qquad t^2+t+1=0 .
\]
So \(t\) is a root of \(X^2+X+1\). It does not lie in \(\FF_2\), and
the subfield generated by \(t\) over \(\FF_2\) has four elements.
\end{proof}

\subsection{Four coordinates}

Suppose \(\FF_4\subseteq\K\). Use Mira's construction
\cite{MiraFour}. Index the coordinates by \(j\in\FF_4\), write
\(z=(j)_{j\in\FF_4}\), and take \(P=\Span\{\ones,z\}=P^\perp\); as
above, the entries of \(z\) are distinct and add up to zero.
For \(i\in\FF_4\) define \(p_i(j)=i^2(i+j)\). For each nonzero
\(i\), take \((p_i,e_i)\) in \(L\) and \((e_i,p_i)\) in \(R\), and
add \((\ones,\ones)\). Indeed \(p_0=0\) and
\(p_i(j)+p_j(i)=(i+j)^3\) for distinct \(i,j\), because
\(i^2(i+j)+j^2(i+j)=(i+j)^3\) and every nonzero element of \(\FF_4\)
has cube one. So \((i+j)^3\) is one off the diagonal and zero on
it. The six products with \(i\ne0\) therefore sum to \(I_4-W\), and
the seven products sum to \(I_4\). Each \(p_i\) lies in \(P\), being
\(i^2(i\ones+z)\), and \(p_i(i)=0\). So only the last pair can start.
The endpoint
counting argument of Lemma~\ref{lem:make} excludes it: the three
vectors \(p_i\) with \(i\ne0\) span \(P\) and lie in \(Q\), so an
endpoint needs two labels from \(L\) and two from \(R\).

\subsection{Six coordinates}

Choose any \(t\in\K\setminus\{0,1\}\), which exists by
Lemma~\ref{lem:twolevel}. Put \(b=1+t\), and take
\[
 z=(0,0,1,1,t,t)^\T,\qquad P=\Span\{\ones,z\},\qquad Q=P^\perp .
\]
Again \(\ones\in P\cap Q\), because the entries of \(z\) add up to zero.
For \(i=0,1,t\) set \(u_i=z+i\ones\)
and support \(v_i\) on the two positions of value \(i\) in \(z\).
The entries on those two positions, in order, are
\[
 v_0:\ (1,1/t),\qquad v_1:\ (t/b,0),\qquad v_t:\ (1/(tb),0).
\]
Write \(c_i\) for the sum of the entries of \(v_i\). Directly
\[
 (c_0,c_1,c_t)=(b/t,t/b,1/(tb)),\qquad
 \sum_i c_i=0,\quad \sum_i i c_i=1,\quad \sum_i i^2 c_i=0 .
\]
Consequently \(F=\sum_i u_i v_i^\T\) maps into \(P\), since \(u_i\in P\),
and fixes \(\ones\) and \(z\): using the two middle identities,
\(F\ones=\sum_i c_i u_i=\ones\) and \(Fz=\sum_i i c_i u_i=z\).
Each term has zero diagonal, because \(u_i\) vanishes on the support
of \(v_i\).

By Lemma~\ref{lem:make} we must also write \(G=I_6-W-F^\T\) as a sum
of five outer products with first factor in \(Q\) and disjoint factor
supports. Lemma~\ref{lem:split} does this as soon as \(Q\) is the
column span of a suitable matrix. Use
\[
 D=\operatorname{diag}(b,b,t,t,1,1)
 \begin{pmatrix}
  0&t&t&0&0\\
  1&0&1&0&0\\
  1&0&0&1&0\\
  0&t&b&1&0\\
  0&t&0&0&t\\
  1&0&b&0&t
 \end{pmatrix}.
\]
Rows \(1,2,3,5\) have exactly two nonzero entries, opposite in sign.
Adding successive pairs of rows gives \(b,t,1\) times the common
row \((1,t,b,0,0)\). Pairing a column with \(\ones\) therefore gives
\(b+t+1=0\) times an entry of that row, and pairing with \(z\) gives
\(t+t=0\) times the same entry. So the columns lie in \(Q\). Rows \(1,2,3,5\) are independent, so these columns span \(Q\), which has
dimension four.
Also \(D\ones=0\).

Rows \(4\) and \(6\) have three nonzero entries, so
Lemma~\ref{lem:split} does not apply to them directly, and we repeat
its argument. Solve \(Dx=Ge_j\) for each \(j\); this is possible
because \(Ge_j\) lies in the column span of \(D\).
As in Lemma~\ref{lem:split}, we
need the entries of \(x\) on the support of row \(j\) to agree. After
their common value is subtracted from every entry of \(x\), the
\(j\)-th column of \(Z\) vanishes on that support.
Rows \(1,2,3,5\) have just two nonzero entries, and the assertion
follows from the zero diagonal. For \(j=4\) use \(G_{1,4}=0\), since
\(F_{4,1}=1\). Row 1 gives \(x_2=x_3\), and row 4 then gives
\(x_4=x_3\). For \(j=6\) use \(G_{2,6}=0\), since \(F_{6,2}=1\).
Row 2 gives \(x_1=x_3\), and row 6 gives \(x_5=x_3\).
Subtracting the common value from all entries now splits \(G\) into
five terms as required. Lemma~\ref{lem:make} gives rank nine.
Here are the last two verifications in detail. We have
\(G_{1,4}=1+F_{4,1}\) and \(F_{4,1}=u_0(4)v_0(1)=1\). Row 1 reads
\(bt(x_2+x_3)=G_{1,4}\), and row 4 reads
\(t^2x_2+tbx_3+tx_4=G_{4,4}=0\). With \(x_2=x_3\) the left side is
\(t(t+b)x_3+tx_4=tx_3+tx_4\). Similarly \(F_{6,2}=u_0(6)v_0(2)=1\).
Row 2 reads \(b(x_1+x_3)=G_{2,6}\), and row 6 reads
\(x_1+bx_3+tx_5=G_{6,6}=0\), so \(tx_5=(1+b)x_3=tx_3\).

\subsection{The two exceptional ranks}

The following construction works over every field of characteristic
two for even \(k\ge4\). Put \(a=\sum_{j=1}^{k-2}e_j\), \(b=e_{k-1}\),
\(c=e_k\), and \(P=\Span\{a+b,b+c\}\). Use these \(k+4\) pairs.
\[
\begin{array}{c@{\quad}l}
 L &(b+c,e_1),\quad(a+c,b),\quad(a+b,c)\\
 R &(e_i,\ones+e_i)\quad(1\le i\le k-2),\quad(b,a)\\
 \text{Extra} &(a+b,a),\quad(b+c,e_1+b+c)
\end{array}
\]
Write each pair as its outer product.
The indexed terms in \(R\) sum to
\(\sum_{i=1}^{k-2}e_i e_i^\T+a\ones^\T\). In the total sum the
two terms involving \((b+c)e_1^\T\) cancel: the first pair of \(L\)
contains it, and the last extra pair contains
\((b+c)(e_1+b+c)^\T\). Use \(\ones=a+b+c\).
Collecting coefficients
of \(a^\T,b^\T,c^\T\) outside the displayed partial identity
\(\sum_{i=1}^{k-2}e_ie_i^\T\) gives
\(0,b,c\), respectively. Thus the entire sum is \(I_k\).
Only the extra pairs can start, because in every other pair the two
factors have disjoint supports. The \(u\)'s in \(L\) and the extra
pairs lie in \(P\), and the \(v\)'s in \(R\) and the extra pairs lie in
\(P^\perp\), using that \(k-2\) is even for the vectors \(a\) and
\(\ones+e_i\). Since \(\dim P=2\), every endpoint needs at least
\(k-2\) vectors \(u_i\) outside \(P\), which are available only in
\(R\), and at least two labels from \(L\). This proves separation.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:characteristic}]
Proposition~\ref{prop:rank} and Section~\ref{sec:fields} give the rank
and characteristic restrictions: separation requires
\(r\ge k+3\), and it exists over \(\K\) only if the characteristic is
a prime \(p\) with \(p\mid k\) and \(k\ge2p\).
Lemma~\ref{lem:twolevel} raises the
lower bound by one in the two exceptional cases. The constructions in
Sections~\ref{sec:construction} and~\ref{sec:small} attain every
stated minimum: Section~\ref{sec:construction} covers all odd
characteristics and characteristic two with \(k\ge8\), and
Section~\ref{sec:small} covers the sizes four and six. Appending zero
pairs as in Section~\ref{sec:fields}
gives all larger difference sizes.
\end{proof}

\section{Four elements that cannot move in four exchanges}\label{sec:four}

Mira \cite{MiraFour} gives a binary example in rank eight.
We include the following instance to compare paths of different
lengths and to use its first four columns again in
Section~\ref{sec:targets}.

Work over the field \(\FF_2\) of two elements. Put \(B=(b_1,\ldots,b_8)\)
equal to the coordinate basis. From here on a string of digits in
typewriter font lists the nonzero coordinates of a vector. Thus
\(\vect{137}=b_1+b_3+b_7\). The other basis \(A\) has the following columns.
\[
\begin{array}{c@{\quad}cccccccc}
\toprule
j&1&2&3&4&5&6&7&8\\
\midrule
a_j&\vect{23478}&\vect{137}&\vect{1258}&\vect{1268}&
\vect{67}&\vect{48}&\vect{456}&\vect{1236}\\
\bottomrule
\end{array}
\]
Prescribe \(X=\{a_1,a_2,a_3,a_4\}\). We need two lists of vectors
of length four, as in Section~\ref{sec:fields}. For each \(i\), let \(v_i\) record which columns of
\(X\) use coordinate \(i\). Define a linear map \(U\colon\FF_2^8\to
\FF_2^4\) by \(Ub_i=u_i\), with values as follows.
\begin{equation}\label{eq:table}
\begin{array}{c@{\quad}ccc@{\qquad}ccc@{\qquad}cc}
\toprule
i&1&2&3&4&5&6&7&8\\
\midrule
u_i&\vect{1}&\vect{2}&\vect{3}&\vect{34}&\vect{124}&\vect{123}&\vect{123}&\vect{34}\\
v_i&\vect{234}&\vect{134}&\vect{12}&\vect{1}&\vect{3}&\vect{4}&\vect{12}&\vect{134}\\
\bottomrule
\end{array}
\end{equation}
Let us check the table. Adding the indicated columns gives \(U[a_1\,\cdots\,a_8]=[I_4\mid 0]\).
For instance, \(Ua_1=u_2+u_3+u_4+u_7+u_8=\vect{1}\).
From this we check that \(A\) is a basis.
In any linear relation among the eight \(a_j\), applying \(U\)
shows that the first four coefficients are zero. Coordinates \(2,5,7,8\) then force
the coefficients of \(a_8,a_7,a_5,a_6\), respectively, to vanish:
among \(a_5,\ldots,a_8\) only \(a_8\) meets coordinate \(2\), only
\(a_7\) meets coordinate \(5\), only \(a_5\) meets coordinate \(7\), and
only \(a_6\) meets coordinate \(8\).
So there is no relation. It also follows that \(u_i\) records
the first four coordinates of \(b_i\) in the basis \(A\), so the two
lists are the columns of the paired matrices of Section~\ref{sec:fields}.

\subsection{Which partners can be used?}

A single replacement in a basis is legal precisely when the coefficient
of the outgoing element in the incoming vector is nonzero. For the
swap \(a_j\swap b_i\) this test must hold in both bases.
The coefficient of \(a_j\) in \(b_i\) is \(u_i(j)\), and the
coefficient of \(b_i\) in \(a_j\) is \(v_i(j)\).
Consequently \(j\) must occur in both strings in column \(i\) of
\eqref{eq:table}. This happens only in the columns \(7\) and \(8\). The only first partners are \(b_7\), for \(a_1\) or
\(a_2\), and \(b_8\), for \(a_3\) or \(a_4\).

Now let \(D\subseteq\{1,\ldots,8\}\) index four partners.
On the left we keep \(a_5,\ldots,a_8\). Modulo their span the
incoming columns have coordinates \(u_i\), \(i\in D\).
On the right we keep the \(b_i\) with \(i\notin D\). The remaining
matrix has rows \(v_i^\T\), \(i\in D\). Thus an endpoint requires both
lists of four vectors to be independent, which is \eqref{eq:minors}
with \(J=[4]\).

For \(i\notin\{1,2,3\}\), every \(u_i\) belongs to the plane
\(P=\Span\{\vect{34},\vect{124}\}=\{0,\vect{34},\vect{124},\vect{123}\}\),
a two-dimensional subspace of \(\FF_2^4\). For \(i\notin\{4,5,6\}\), every \(v_i\) belongs to the plane
\(Q=\Span\{\vect{234},\vect{134}\}=\{0,\vect{12},\vect{134},\vect{234}\}\).
The four \(u\)'s of an endpoint must span \(\FF_2^4\), so at least two
of them lie outside \(P\). These are available only at the indices
\(1,2,3\). Similarly at least two of the \(v\)'s must lie outside \(Q\),
available only at \(4,5,6\).
We must take at least two indices from each of these disjoint triples.
This accounts for all four places. Neither first partner can occur in
an endpoint. In a serial exchange a first partner stays on the left
throughout, so it would have to belong to the endpoint. The
prescribed set therefore fails.

In fact all nine choices of two indices from each triple work as
endpoints. Among \(u_4,u_5,u_6\) any two span \(P\), and \(u_1,u_2,u_3\)
give the three distinct nonzero classes modulo \(P\). Among \(v_1,v_2,v_3\) any two span \(Q\), and
\(v_4,v_5,v_6\) give the three distinct nonzero classes modulo \(Q\).
So any two indices from each triple pass both tests. This explains how nine possible endpoints can all be
inaccessible in four exchanges.

\subsection{Two ways around the obstruction}

The following sequences agree for three steps. In the first column of
trades we return \(b_7\) at step four. In the second we let \(a_5\)
leave before \(a_4\).
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Step & Transfer of \(X\) & Full reversal\\
\midrule
1 & \(a_1\swap b_7\) & \(a_1\swap b_7\)\\
2 & \(a_2\swap b_1\) & \(a_2\swap b_1\)\\
3 & \(a_3\swap b_4\) & \(a_3\swap b_4\)\\
4 & \(b_7\swap b_2\) & \(a_5\swap b_2\)\\
5 & \(a_4\swap b_5\) & \(a_4\swap b_5\)\\
6 & & \(a_6\swap b_8\)\\
7 & & \(a_7\swap b_6\)\\
8 & & \(a_8\swap b_3\)\\
\bottomrule
\end{tabular}
\end{center}
Here is a short way to check the reversal. Write \(A=[a_1\,\cdots\,a_8]\)
in \(B\)-coordinates, and let \(A[D,J]\) denote the submatrix with
rows \(D\) and columns \(J\).
If \(J,D\) list the indices sent from \(A,B\)
so far, the right basis consists of the unit columns indexed by
\(D^c\) and the columns \(a_j\), \(j\in J\). Expanding along the unit columns gives the test
\(\det A[D,J]\ne0\). The left basis consists of the columns \(a_j\),
\(j\in J^c\), and the unit columns indexed by \(D\). Here the test is
\(\det A[D^c,J^c]\ne0\). Complements are taken in
\(\{1,\ldots,8\}\). The two determinants at every step are \(1\).
For example, after step four of the reversal we have
\(J=\{1,2,3,5\}\) and \(D=\{1,2,4,7\}\). The two matrices
\(A[D,J]\) and \(A[D^c,J^c]\), with
indices in increasing order, are
\[
  \begin{pmatrix}0&1&1&0\\1&0&1&0\\1&0&0&0\\1&1&0&1\end{pmatrix},
  \qquad
  \begin{pmatrix}0&0&0&1\\0&0&1&0\\1&0&1&1\\1&1&0&0\end{pmatrix}.
\]
For the five-step sequence, the fourth state instead has
\(J=\{1,2,3\}\), \(D=\{1,2,4\}\): \(b_7\) has been returned and
replaced by \(b_2\). By \eqref{eq:minors} the state is legal.
The projections of the \(u_i\)
to these three coordinates give \(\vect{1},\vect{2},\vect{3}\).
The projections of the \(v_i\) give
\(\vect{23},\vect{13},\vect{1}\). Both are bases. The last state
is the endpoint indexed by \(\{1,2,4,5\}\). Five exchanges are therefore
necessary and sufficient when a partner may be returned: four are
impossible because the prescribed set fails.

\section{A computer-assisted classification for binary four-sets}
\label{app:binary}

Only the necessity direction of Theorem~\ref{th:classification}
requires the large finite search. We give the reduction including
its deletion invariant. The field and rank theorem above is independent
of the search.

\subsection{The six planes}

From here on the field is \(\FF_2\) and \(k=4\). Call the ordered pair
\((u_i,v_i)\) in \eqref{eq:identity} the
\emph{type} of partner \(i\). If either vector is zero its term
vanishes and the partner cannot occur among the incoming labels of any
state in \eqref{eq:minors}. Ignore
such pairs. Let \(H\) be the set of remaining types, forgetting
multiplicity. Two labels of the same type cannot occur together in a
legal state, by \eqref{eq:minors}, since two columns of \(U[J,D]\) would
coincide. Hence the existence of a serial
exchange depends only on \(H\), although multiplicities enter
\eqref{eq:identity}.

In the notation of Section~\ref{sec:four}, the two planes are
\[
 P_0=\{0,\vect{34},\vect{124},\vect{123}\},\qquad
 P_0^\perp=\{0,\vect{12},\vect{134},\vect{234}\}.
\]
Let \(\pl\) be the set of coordinate permutations of \(P_0\).
There are six planes. Each is specified by the two positions of its
unique vector of weight two; the weight of a vector is its number of
nonzero coordinates. The two weight-three vectors are obtained
by adjoining either of those positions to the complementary pair.
For \(P\in\pl\), let \(\types(P)\) consist of the nonzero types satisfying
\begin{align*}
 &u\in P\ \text{or}\ v\in P^\perp,\\
 &\supp(u)\cap\supp(v)\ne\varnothing
       \ \Longrightarrow\ u\in P\ \text{and}\ v\in P^\perp .
\end{align*}
Here a type is \emph{nonzero} if both its vectors are nonzero, and
\(\supp\) denotes the set of nonzero coordinates.
For \(P_0\) there are nine types in
\((P_0\setminus\{0\})\times(P_0^\perp\setminus\{0\})\). Call them the
\emph{internal} types. They satisfy both conditions. The remaining
eight types in \(\types(P_0)\) have disjoint supports. Call them the
\emph{external} types. They are
\begin{equation}\label{eq:eight}
\begin{array}{llll}
(\vect{1},\vect{234}),&(\vect{2},\vect{134}),&
(\vect{3},\vect{12}),&(\vect{4},\vect{12}),\\
(\vect{34},\vect{1}),&(\vect{34},\vect{2}),&
(\vect{124},\vect{3}),&(\vect{123},\vect{4}).
\end{array}
\end{equation}

\begin{theorem}[Computer-assisted]\label{th:classification}
A prescribed binary four-set fails to admit a serial symmetric exchange
if and only if \(H\subseteq\types(P)\) for some \(P\in\pl\).
In every failure the first and final partners are separated.
\end{theorem}

\begin{proof}[Proof of sufficiency]
Suppose \(H\subseteq\types(P)\). In an endpoint the four vectors \(u\)
are independent, so at least two of them lie outside the plane \(P\).
The four vectors \(v\) are independent too, so at least two lie
outside \(P^\perp\).
By the first condition on \(\types(P)\), a type with \(u\notin P\) has
\(v\in P^\perp\). So the
two requirements fall on disjoint pairs of labels, and together they
exhaust the four places. Every type of the endpoint therefore has
\(u\in P\) or \(v\in P^\perp\), and the
second condition gives it disjoint supports. A first partner has
overlapping supports. So no first partner belongs to the endpoint,
and the first and final partners are separated.
\end{proof}

\subsection{Finite verification of necessity}\label{sec:finite}

Now let \(H\) fail.
There are \(15^2=225\) nonzero types. Two necessary conditions on any
failing set \(H\) suffice for the search. Its outer products must span
\(I_4\) by \eqref{eq:identity}, and no four of its types can be ordered
to give a legal chain. We describe the deletion rule so that the
calculation can be repeated without generating matroids of unbounded
rank.

\paragraph{Reachable triples.}
A type can start in coordinate \(j\) exactly when both its vectors
have a \(1\) there. For two types record each two-element coordinate set \(J\) for which
the two projected \(u\)'s and the two projected \(v\)'s are respectively
independent, and one of the two types can start in a coordinate of \(J\).
These are exactly their reachable two-step states: the first trade
pairs one type with a coordinate of \(J\) where it can start, and after
the second trade the tests \eqref{eq:minors} hold on \(J\).

For a triple of types, both lists of three vectors must be independent
in \(\FF_2^4\), and the three trades take place in three coordinates.
If the lists are independent, let \(x,y\) be the unique nonzero vectors
orthogonal to the two lists, respectively. Omitting coordinate \(j\)
preserves independence of the two lists exactly when \(x_j=y_j=1\).
Indeed, the kernel of this projection is the line through \(e_j\),
which must meet each of the two spans trivially. The triple is
reachable if and only if some such \(j\) can be omitted and a pair in
the triple reaches a two-step state avoiding \(j\). A reachable triple
can be completed by exactly the types \((u,v)\) for which
\(x^\T u=y^\T v=1\): the fourth vector must lie outside each span.

\paragraph{Deletion rule.}
Initially retain all subsets of the 225 types of sizes one, two and
three. For each retained set \(S\), form a pool of types \(d\) by the
following two tests.
\begin{enumerate}
\item Every nonempty subset of \(S\cup\{d\}\) of size at most three must
still be retained. Members of \(S\) itself are eligible.
\item If \(S\) is a reachable triple, remove all types completing it.
\end{enumerate}
Delete \(S\) if the outer products of the pool do not span \(I_4\).
Subsets containing a deleted set may also be discarded.
Continue until no further deletion is possible.

To justify the rule, suppose \(H\) comes from a failure, and that so
far no subset of \(H\) of size at most three has been deleted.
Let \(S\subseteq H\) have size at most three. Every member of \(H\)
lies in the pool of \(S\).
Indeed, the first test keeps all of \(H\), because every
nonempty subset of \(S\cup\{d\}\) of size at most three is again a
subset of \(H\). The
second cannot remove a member of \(H\) without giving a serial
exchange. Thus the pool contains a set of products spanning \(I_4\),
namely those of \(H\), and \(S\) survives. Inductively,
every subset of \(H\) of size at most three survives.
This argument also permits deletions to be made one at a time.

\paragraph{The surviving graph.}
Join two surviving types when their pair survives. The computation
leaves 74 vertices and 780 edges. Every failing \(H\) is a clique,
that is, a set of pairwise adjacent vertices. It lies in a maximal
clique whose products still span \(I_4\). Enumerating all maximal
cliques and testing all their subset sums gives the following counts.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Number of vertices in a maximal clique&4&7&17\\
\midrule
Maximal cliques&2&8&6\\
Maximal cliques whose products span \(I_4\)&0&0&6\\
\bottomrule
\end{tabular}
\end{center}
For this comparison one may start with all vertices as candidates
and none excluded. At a node with current clique \(K\), branch on a
candidate \(v\), intersect the candidate and excluded sets with its
neighbors, and continue with \(K\cup\{v\}\). On return move \(v\)
from candidate to excluded. A clique is reported exactly when both
sets are empty. Indeed every possible extension is either still a
candidate or was covered by an earlier branch. The six maximal cliques
spanning \(I_4\) agree as sets with the six \(\types(P)\), \(P\in\pl\). This completes the computer-assisted
necessity argument for Theorem~\ref{th:classification}.\hfill\(\square\)

\paragraph{Minimum rank.}
Only types with odd multiplicity contribute to the sum in
\eqref{eq:identity}. The same subset enumeration gives the following
numbers of distinct subsets of the six cliques summing to \(I_4\),
with coordinates labeled.
\[
\begin{array}{c@{\quad}rrrrrr}
\toprule
\text{Size}&8&9&10&11&12&13\\
\midrule
\text{Number}&72&168&144&144&168&72\\
\bottomrule
\end{array}
\]
All other sizes have count zero. Every such subset has at least eight
types. Thus at least eight partners are needed
in a binary failure. Section~\ref{sec:four} attains this bound. This recovers the
minimum binary rank in \cite{MiraBinary}.

\subsection{Consequences of the classification}

\begin{corollary}\label{cor:regular}
Every prescribed four-set admits a serial symmetric exchange in a
binary matroid that is also representable over a field of characteristic
different from two. In particular this holds for every regular matroid.
\end{corollary}
\begin{proof}
The first and final partners are determined by the bases alone.
By Theorem~\ref{th:classification} a binary failure separates these sets.
Applying Theorem~\ref{th:characteristic} to the other representation would
force its characteristic \(p\) to satisfy \(2p\le4\), hence \(p=2\).
A regular matroid is representable over every field \cite{Oxley}.
\end{proof}
The hypothesis is in fact equivalent to regularity \cite{Oxley}. A
binary matroid representable over a field of characteristic different
from two has no minor \(F_7\) or \(F_7^*\), since neither is
representable over such a field, and Tutte's theorem applies. For
regular matroids the corollary also follows from Gabow's conjecture,
which Bérczi, Mátravölgyi and Schwarcz \cite{BMS} proved: a full
reversal puts any prescribed set first. The proof above is independent
of that result.

\begin{corollary}\label{cor:five}
In a binary matroid, at most five symmetric exchanges suffice to
reach an endpoint for any prescribed four-set. This is sharp.
\end{corollary}
\begin{proof}
We need only treat a failure. Permute coordinates so that
\(H\subseteq\types(P_0)\). We will use labels of the following types,
where the same symbol denotes the chosen label and its type.
\[
 p_1=(\vect{1},\vect{234}),\quad p_2=(\vect{2},\vect{134}),\quad
 f=(\vect{34},\vect{1}),\quad g=(\vect{124},\vect{3}).
\]
We first check that such labels exist. Over \(\FF_2\) only types of odd
multiplicity matter in a product with \eqref{eq:identity}.
Multiply \eqref{eq:identity} on the left by \(\vect{12}^{\T}\).
Only \(p_1,p_2\) contribute, and both have odd multiplicity since
\(\vect{12}=\vect{234}+\vect{134}\).
Multiplication on the right by
\(\vect{34}\) similarly forces odd multiplicity for \(g\) and
\((\vect{123},\vect{4})\). Now multiply on the right by \(\vect{124}\).
The nine internal types vanish, and inspection of \eqref{eq:eight}
gives \(\vect{124}=\vect{123}+\vect{34}\), forcing an odd combined
multiplicity for \((\vect{34},\vect{1})\) and \((\vect{34},\vect{2})\).
Swapping coordinates 1 and 2 if needed gives \(f\).
Finally, the first diagonal entry of \eqref{eq:identity} is a sum over
labels whose two vectors both have a \(1\) in coordinate 1. Among
\(\types(P_0)\) these are exactly the internal types
\(\{\vect{123},\vect{124}\}\times\{\vect{12},\vect{134}\}\). So the
entry supplies a fifth
label \(d\in\{\vect{123},\vect{124}\}\times\{\vect{12},\vect{134}\}\).

Use the following trades. The last two columns list the projected
vectors at the state after the trade, in the order of the partners on
the left. A slash separates the two possible values of a projection of \(d\).
\begin{center}\small
\begin{tabular}{@{}cccc@{}}
\toprule
Trade & Partners on the left & Projected \(u\)'s & Projected \(v\)'s\\
\midrule
\(a_1\swap d\) & \(d\)& \(\vect{1}\)& \(\vect{1}\)\\
\(a_2\swap p_1\)& \(d,p_1\)& \(\vect{12},\vect{1}\)&
  \(\vect{12}/\vect{1},\vect{2}\)\\
\(a_3\swap f\)& \(d,p_1,f\)& \(\vect{123}/\vect{12},\vect{1},\vect{3}\)&
 \(\vect{12}/\vect{13},\vect{23},\vect{1}\)\\
\(d\swap p_2\)& \(p_2,p_1,f\)& \(\vect{2},\vect{1},\vect{3}\)&
 \(\vect{13},\vect{23},\vect{1}\)\\
\(a_4\swap g\)& \(p_2,p_1,f,g\)&
 \(\vect{2},\vect{1},\vect{34},\vect{124}\)&
 \(\vect{134},\vect{234},\vect{1},\vect{3}\)\\
\bottomrule
\end{tabular}
\end{center}
Each list is independent, so \eqref{eq:minors} proves legality at
each step. The last state is the endpoint with types
\((p_2,p_1,f,g)\). Only \(d\) is used twice.
Each required type has an actual label by the parity
argument. Further labels, even if their types have even multiplicity,
do not affect any of the indicated minors. Sharpness follows from
Section~\ref{sec:four}.
\end{proof}

\begin{corollary}\label{cor:triple}
In a binary matroid with \(|A\setminus B|\ge4\), every prescribed
triple in \(A\setminus B\) lies in a four-set admitting a serial
symmetric exchange. The ordering of the enlarged set is free.
\end{corollary}
\begin{proof}
Contract the common elements. In the coordinates of Section~\ref{sec:fields}
define \(w_j\in\FF_2^r\) by \(w_j(i)=(A^{-1})_{ji}A_{ij}\), the product
of the coefficients of \(a_j\) in \(b_i\) and of \(b_i\) in \(a_j\).
Then \(\sum_{j=1}^r w_j=\ones\) by the diagonal of \(AA^{-1}\).
Let four prescribed elements form a failing set, and put their columns
first. For every partner \(i\), the four corresponding entries of the
\(w_j\) sum to \(u_i^\T v_i\). In a failing four-set,
\(u_i^\T v_i=0\)
by separation and
Lemma~\ref{lem:annihilator} for first partners, and by disjoint supports
otherwise. Thus the four corresponding \(w_j\) sum to zero.

Fix a triple of columns. If every extension of the triple failed,
each \(w_j\) outside the triple would equal the sum \(w\) on the
triple, and the \(w_j\) on the triple would sum to zero.
Summing over all \(r\) columns
gives \(\ones=(r-2)w\), impossible for even \(r\). For odd \(r\ge5\) it
gives \(w=\ones\). Then \(A_{ij}=1\) for every \(i\) and every outside
column \(j\). At least two outside columns of \(A\) would then
both be all ones, contradicting invertibility.
\end{proof}
McGuinness \cite{McG} proved that a prescribed triple in a binary
matroid has a serial symmetric exchange on its own. The corollary asks
for a longer exchange and leaves the fourth element free.

\section{The cost of prescribing the endpoint}\label{sec:targets}

Throughout this section \(X=\{a_1,a_2,a_3,a_4\}\) is a failure in a
binary matroid. Contract the common elements and write \(C=A\setminus X\)
for the elements that are not prescribed.
By Theorem~\ref{th:classification}, after permuting coordinates we have
\(H\subseteq\types(P_0)\). Put \(Q_0=P_0^\perp\). Recall from
Section~\ref{app:binary} the nine \emph{internal} types, those with
\(u\in P_0\) and \(v\in Q_0\). Name the eight
external types in \eqref{eq:eight} as follows.
\[
\begin{array}{ll}
p_1=(\vect{1},\vect{234}),&p_2=(\vect{2},\vect{134}),\\
r_3=(\vect{3},\vect{12}),&r_4=(\vect{4},\vect{12}),\\
q_3=(\vect{124},\vect{3}),&q_4=(\vect{123},\vect{4}),\\
s_1=(\vect{34},\vect{1}),&s_2=(\vect{34},\vect{2}).
\end{array}
\]
Thus \(s_1,q_3\) are \(f,g\) in Corollary~\ref{cor:five}.
The \emph{distance} to an endpoint \(Y\) is the least number of
exchanges on a path that reaches \(Y\).

\subsection{The twenty-five possible choices of types}

Every endpoint uses two labels with \(u\) outside \(P_0\) and two
with \(v\) outside \(Q_0\). Sort the eight external types into six
classes. For the first two labels, the three classes
\[
 \{p_1\},\ \{p_2\},\ \{r_3,r_4\}
\]
give the three distinct nonzero values of \(u\) modulo \(P_0\),
and also the three distinct nonzero vectors \(v\) in \(Q_0\).
For the other two labels the classes
\(\{q_3\},\{q_4\},\{s_1,s_2\}\) have the analogous property with
\(v\) modulo \(Q_0\) and \(u\) in \(P_0\).
Choosing two distinct classes on each side is therefore necessary and
sufficient to meet both basis tests: the two chosen \(u\)'s and the
two chosen \(v\)'s must each be independent.
The row and column headings in
Table~\ref{tab:helpers} list the possible pairs. A cell is available
in the instance if its four types are present. Every choice of one
label of each of these types gives an endpoint.

\begin{table}[ht]
\centering
\begin{tabular}{@{}c@{\qquad}ccccc@{}}
\toprule
 & \(q_3q_4\)&\(q_3s_1\)&\(q_3s_2\)&\(q_4s_1\)&\(q_4s_2\)\\
\midrule
\(p_1p_2\)&0&7&7&7&7\\
\(p_1r_3\)&7&8&7&7&0\\
\(p_1r_4\)&7&7&0&8&7\\
\(p_2r_3\)&7&7&8&0&7\\
\(p_2r_4\)&7&0&7&7&8\\
\bottomrule
\end{tabular}
\caption{Number of internal types that can serve as the first partner
on a five-trade path to this endpoint with \(C\) fixed. The count
uses all eight possible starting types, whether present or absent.}
\label{tab:helpers}
\end{table}

\begin{proposition}[Computer-assisted]\label{prop:fixed}
When \(C\) must stay in place, the distance to a given endpoint is
five for the positive cells of Table~\ref{tab:helpers} and six for
the zero cells.
\end{proposition}
\begin{proof}
Write \(Y\) for the endpoint. Consider a path of length five with
\(C\) fixed. The left basis has four places besides \(C\), and at
the end they hold \(Y\).
The first trade must bring in a partner \(d\) outside \(Y\)
by separation, and \(d\) must leave again later.
All four elements of \(X\) and \(d\) must leave the left basis, so
they exhaust the five departures. All four remaining
arrivals must be the members of \(Y\). In particular no other
temporary label can participate.

A first partner has overlapping supports.
Among the nine internal types, only \((\vect{34},\vect{12})\) has
disjoint supports, so the other eight are the candidates for \(d\).
For each candidate \(d\),
compute the entry for \(Y\) by the following finite test.
\begin{enumerate}
\item List all \(5!-4!=96\) orders of the four prescribed labels and
\(d\) in which \(d\) is not first. For each such departure order try
the \(24\) arrival orders beginning with \(d\) followed by \(Y\) in
arbitrary order.
\item Start with \(J=D=\varnothing\). When a prescribed label leaves,
insert its index in \(J\). When \(d\) leaves, remove it from \(D\).
Insert the arriving partner in \(D\). Reject the order as soon as
either projected list of columns on \(J,D\) is dependent.
\item Count \(d\) once if at least one order passes all five tests.
\end{enumerate}
These are precisely the two tests in \eqref{eq:minors}. This gives
Table~\ref{tab:helpers} in \(25\cdot8\cdot96\cdot24=460{,}800\) trials.
As a second calculation, for a fixed \(d,Y\) start with the four
unit columns in the two representations of \eqref{eq:two}. At each
common basis, that is each pair of lists independent in both
representations, remove a member of \(X\cup\{d\}\) still present, and
insert \(d\) at the first step or an unused member of \(Y\) thereafter.
Sum over the resulting common bases, assigning count one to \(Y\).
The two calculations agree on the number of orders for every
\((Y,d)\).

It remains to check that a positive entry admits an actual first
label. Say that a type \emph{covers} the positions where it can
start. The four positions of the diagonal must be covered in
\eqref{eq:identity}, and in a failure the covering labels are
internal. Each starting type covers exactly two diagonal positions.
Indeed its two vectors are orthogonal, they have weights two or three,
and they meet. So at least two distinct starting types occur in the
instance. A positive entry misses at most one of the eight types, hence admits an actual first
label. This reasoning allows arbitrary multiplicities, including
types of positive even multiplicity.

At a zero entry no such five trades exist. So the distance is six,
and we exhibit a path. In the upper left cell
replace \(q_4\) by an available \(s_i\), which exists by the parity
argument in Corollary~\ref{cor:five}. In any other zero cell replace
the \(r\)-type by the missing \(p\)-type, also present by that
argument. Each change gives a positive cell and changes only one
label. The new endpoint \(Y'\) is reached in five steps by the first
part.
Both \(Y'\) and \(Y\) give bases on both sides, and they differ in
one label, so trading the differing labels is
a legal sixth step.
\end{proof}

\subsection{Allowing every label to move}

Call a path \emph{unrestricted} if every label may move, so that
neither \(C\) nor any other part of a basis is held fixed.

\begin{lemma}\label{lem:sides}
For any two bases in a finite matroid, let \(Y\) be an endpoint of a
\(k\)-set \(X\). In every path of length \(k+1\) to this endpoint,
either \(A\setminus X\) stays on the left throughout or \(B\setminus Y\)
stays on the right throughout.
\end{lemma}
\begin{proof}
Suppose a member of \(A\setminus X\) leaves the left basis at some
point. It must return, because the final left basis \(A-X+Y\)
contains \(A\setminus X\). That return and the \(k\) required arrivals from \(Y\) exhaust the \(k+1\) arrivals
on the left. So no other label arrives on the left. In particular no
member of \(B\setminus Y\) can leave the right, because a departure
from one basis is an arrival on the other.
\end{proof}

For a zero cell there is consequently a short test for unrestricted
distance five. By Proposition~\ref{prop:fixed} there is no such path
with \(C\) fixed. By Lemma~\ref{lem:sides}, a path of length five
either keeps \(C\) on the left throughout or keeps \(B\setminus Y\)
on the right throughout. Consider the second case and read the path
backwards, interchanging the two holdings: mark \(Y\) and require
\(X\) as its endpoint. The same counting applies. The five departures
are the four members of \(Y\) and one temporary partner, which
arrives first and belongs to the original \(A\setminus X\). The first
trade cannot directly pair a member of \(Y\) with a member of \(X\),
by the original separation. So
try each possible temporary partner in \(A\setminus X\) and the same
\(96\cdot24\) orders, testing both bases directly. The reversed
prescription may or may not be a failure. Together
with the original orientation it is exhaustive by Lemma~\ref{lem:sides}.
In particular, given a binary failure and an endpoint, one can decide
between distances five and six with \(O(r)\) independence queries
by trying the orders on both sides.

\begin{proposition}\label{prop:six}
In rank eight a specified endpoint can require six exchanges even
with all intermediate trades allowed.
\end{proposition}
\begin{proof}
Keep \(B\) from Section~\ref{sec:four}. Replace the last four
columns completing the prescribed set so that the full list for
\(A\) is now
\[
 \vect{23478},\ \vect{137},\ \vect{1258},\ \vect{1268},\
 \vect{67},\ \vect{456},\ \vect{568},\ \vect{1236}.
\]
In terms of the old columns the sixth and seventh have become
\(a_7\) and \(a_6+a_7\), an invertible change within the span of
the fixed labels. We use \(a_i\) for the new list from now on.
Mark the first four and set \(Y=\{b_1,b_2,b_5,b_6\}\).

In the forward direction the types in \eqref{eq:table} are unchanged,
because they depend only on the span of the unmarked columns.
For the other direction use \(B\) first and order the marked labels
as \(b_1,b_2,b_5,b_6\). If \(A\) denotes the new matrix, take rows
\(1,2,5,6\) of \(A\) and \(A^{-\T}\) for the two lists, by
Section~\ref{sec:fields}. The two computations give the following
types, indexed by \(b_i\) in the first row and \(a_i\) in the second.
\[
\begin{array}{c@{\quad}cccccccc}
\toprule
 i&1&2&3&4&5&6&7&8\\
\midrule
 \text{Forward}&p_1&p_2&r_3&s_1&q_3&q_4&
  (\vect{123},\vect{12})&(\vect{34},\vect{134})\\
 \text{Other side}&p_2&p_1&q_4&q_3&r_4&
  (\vect{34},\vect{134})&s_1&(\vect{124},\vect{12})\\
\bottomrule
\end{array}
\]
Both rows lie in \(\types(P_0)\) and in both directions the desired
endpoint is the upper left cell of Table~\ref{tab:helpers}. By
Proposition~\ref{prop:fixed}, neither
side admits a five-trade path fixing its unmarked labels. By
Lemma~\ref{lem:sides} five trades are impossible even without either
restriction. A six-trade path is
\[
 a_1\swap b_7,\quad a_2\swap b_1,\quad a_3\swap b_4,\quad
 b_7\swap b_2,\quad a_4\swap b_5,\quad b_4\swap b_6 .
\]
The first five are legal by the unchanged paired columns. The last
replaces one endpoint by another.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:distance}]
Theorem~\ref{th:classification} gives the equivalence.
Corollary~\ref{cor:five} gives the distance to some endpoint,
Proposition~\ref{prop:fixed} the uniform upper bound to a specified
one, and Proposition~\ref{prop:six} its sharpness.
\end{proof}

The gap persists under direct sums. In a direct sum a basis contains
a basis of every summand, so the two bases contain equally many
elements of each summand in every state. An exchange across two summands would
violate these sizes, so any unrestricted path projects to paths
within the summands, with lengths adding to the total length.
Conversely one may concatenate shortest paths. With \(m\) copies of
Proposition~\ref{prop:six} and all \(4m\) marked elements, reaching
some endpoint costs exactly \(5m\) and reaching the union of the
specified endpoints costs exactly \(6m\).

\section{What the paired matrices determine}\label{sec:completion}

Keep the binary failure \(X\). In \(B\)-coordinates, fixing \(U,V\)
fixes the marked columns \(V^\T\) and the span \(\ker U\) of the
unmarked columns, that is, the \(r-4\) columns of \(A\) outside \(X\).
A \emph{completion} chooses an ordered basis of
\(\ker U\) for the remaining columns. This keeps every test
\eqref{eq:minors} unchanged. It can change the matroid on the full
set of labels.

In Proposition~\ref{prop:six}, replace just \(a_6\) by
\(a_6+a_5=\vect{457}\). The endpoint \(Y\) is unchanged. With
the new completion it can be reached in five trades,
\[
 a_5\swap b_6,\quad a_1\swap b_2,\quad a_3\swap b_1,\quad
 a_4\swap b_5,\quad a_2\swap a_5 .
\]
These steps can be checked by elimination on the two bases.
Separation still rules out four. Thus the paired matrices alone
cannot certify distance six when every label may move.

\begin{theorem}\label{th:completion}
Fix the paired matrices of any binary four-element failure.
For each endpoint \(Y\) there is a completion in which that endpoint
is reachable in five trades.
\end{theorem}
\begin{proof}
Positive cells of Table~\ref{tab:helpers} already work for every
completion. For a zero cell we will move one unmarked element first
and return it last. We specify its column \(x\) and the transpose
\(y\) of its row in the inverse matrix. It suffices to have
\begin{equation}\label{eq:helper}
 Ux=0,\qquad Vy=0,\qquad y^\T x=1 .
\end{equation}
Indeed, append \(x\) to \(V^\T\), followed by a basis of
\(\ker U\cap\ker y^\T\). Since \(y^\T\) is nonzero on \(\ker U\),
this intersection has dimension \(r-5\), and the last \(r-4\) columns are a basis of \(\ker U\).
Because \(Vy=0\), the row \(y^\T\)
is zero on all columns except \(x\), where its value is one.

Choose actual labels for the indicated types, always using the labels
of \(Y\) when their types are specified. In this proof \(e_w\) is the
unit vector in the \(B\)-coordinate of the chosen label of type \(w\).
Swapping coordinates \(1,2\) exchanges \(s_1,s_2\), and swapping
coordinates \(3,4\) exchanges \(r_3,r_4\). Up to these swaps there are two cases.
\begin{enumerate}
\item For the upper left cell order \(Y\) as
\((p_1,p_2,q_3,q_4)\). We may assume \(r_3\) is present. In fact,
multiplying \eqref{eq:identity} on the left by \(\vect{134}^\T\)
gives \(\vect{134}=\vect{234}+\vect{12}\) in column notation,
using the odd multiplicity of \(p_1\). Thus \(r_3,r_4\) have odd
combined multiplicity. We can also choose an internal label \(d\)
with \(v_d=\vect{134}\), since position 3 of the diagonal must be
covered and we may interchange \(1,2\). Set \(y=e_{p_2}+e_d\).
\item Each of the four other zero cells can be written, after those
permutations, as \(Y=(p_1,r_3,q_4,s_2)\).
Set \(y=e_{p_1}+e_{p_2}+e_{r_3}\). Here \(p_2\) is available by
Corollary~\ref{cor:five}.
\end{enumerate}
In both cases put \(x=e_{p_1}+e_{p_2}+e_{q_4}+e_{r_3}\).
Then \(Ux=\vect{1}+\vect{2}+\vect{123}+\vect{3}=0\).
In case 1, \(Vy=\vect{134}+\vect{134}=0\). In case 2,
\(Vy=\vect{234}+\vect{134}+\vect{12}=0\).
The supports of \(x,y\) intersect
in one or three positions, respectively, so \(y^\T x=1\). This verifies \eqref{eq:helper}.

For clarity we give the short exchange test with \(B\) as the first
holding. This reverses the orientation: \(Y\) is the prescribed set,
and \(X\) is the endpoint. Mark \(Y\) in the order above. The types
are formed as in Section~\ref{sec:fields}, with \(B\) in place of
\(A\). The temporary partner \(c\)
with column \(x\) has type \((x|_Y,y|_Y)\), where the subscript
denotes restriction to the coordinates indexed by \(Y\).
For \(a_j\), the two vectors are
\((v_i(j))_{i\in Y}\) and \((u_i(j))_{i\in Y}\) in the indicated order.
This gives the following table.
\[
\begin{array}{c@{\quad}ccccc}
\toprule
 & c & a_1&a_2&a_3&a_4\\
\midrule
1&(\vect{124},\vect{2})&p_2&p_1&q_4&q_3\\
2&(\vect{123},\vect{12})&(\vect{2},\vect{13})&
 q_3&p_1&(\vect{13},\vect{4})\\
\bottomrule
\end{array}
\]
Bring in \(c,a_1,a_2,a_3,a_4\) in that order.
In case 1 send out the members of \(Y\) in order \(2,1,4,3\), then
\(c\). In case 2 send them out in order \(1,2,3,4\), then \(c\).
Restricting the displayed pairs to the departed positions gives two
independent lists after each of the first four steps, by direct
substitution in \eqref{eq:minors}. The last step reaches the required
endpoint. Read backwards, this is a path of five trades to \(Y\) in
the original orientation, and it moves \(c\) first and returns it last.
The lower bound of five persists under every completion
because separation depends only on \(U,V\).
\end{proof}

The completion in Theorem~\ref{th:completion} may depend on \(Y\).
The conclusion concerns another realization of the same paired
matrices. The specific input of Proposition~\ref{prop:six} still
requires six trades.

\subsection{The three possibilities at minimum binary rank}

The paired data also allow an exact comparison of the two rank-eight
examples discussed in Section~\ref{sec:intro}: the binary example in
Section~\ref{sec:four} and Mira's \cite{MiraFour}. Here we identify data
under a common permutation of the four coordinates and a permutation
of partner labels.

\begin{corollary}\label{cor:orbits}
For binary four-element failures with \(r=8\) there are exactly three
classes of paired data. In each class the first six types can be
taken to be \(p_1,p_2,r_3,s_1,q_3,q_4\). The last two are given below.
\[
\begin{array}{c@{\qquad}cc}
\toprule
\text{Class}&\text{Seventh type}&\text{Eighth type}\\
\midrule
1&(\vect{124},\vect{12})&(\vect{34},\vect{234})\\
2&(\vect{123},\vect{12})&(\vect{34},\vect{134})\\
3&(\vect{123},\vect{234})&(\vect{124},\vect{134})\\
\bottomrule
\end{array}
\]
The three classes remain distinct if one also allows the simultaneous
interchange of \(u\) and \(v\) in every pair.
\end{corollary}

\begin{proof}
Normalize the plane as in Section~\ref{sec:targets}.
Corollary~\ref{cor:five} and the parity calculation in
Theorem~\ref{th:completion} force \(p_1,p_2,q_3,q_4\), one of
\(r_3,r_4\), and one of \(s_1,s_2\). At least two further labels
must cover the diagonal, since the six external types have disjoint
supports. This exhausts the eight labels. Interchange
\(1,2\) or \(3,4\) as necessary to obtain the six stated types.

Subtracting their six products from \(I_4\) leaves
\[
 \begin{pmatrix}
 1&1&0&0\\1&1&0&0\\0&1&1&1\\1&0&1&1
 \end{pmatrix}.
\]
This matrix has rank two and column space \(P_0\). The two remaining
first factors must form a basis of that plane. Each of the three
unordered bases determines the second factors uniquely by expressing
the four columns in that basis. This gives the table. Each row lies
in \(\types(P_0)\) and completes the identity, hence gives a failure.

Any permutation carrying one normalized list to another must preserve
the six external types as a set, since these are exactly the types
with disjoint supports. Among them only \(r_3\) has support sizes
\((1,2)\) and only \(s_1\) has sizes \((2,1)\). So the permutation
fixes \(r_3\) and \(s_1\), and their supports fix every coordinate.
So the permutation is the identity, and it cannot carry one row of
the table to another. Finally, interchanging the two factors followed
by the coordinate permutation \((1\ 3)(2\ 4)\) preserves the six
external types and each row of the table as sets. This proves the
last assertion.
\end{proof}

Mira's binary example \cite{MiraFour} is in class 1 and
\eqref{eq:table} is in class 2. Both use the same exclusion of
first partners. The classification is of the paired data and leaves
the choice of the unmarked basis open.

\section{Reproducing the calculations}\label{sec:computations}
Run \texttt{bash verification/verify.sh} from the source directory
with Python 3.10 or later and GNU C++17, keeping assertions enabled.
The script regenerates the computed values quoted in this paper and
compares the results with the six files under
\texttt{verification/expected}, stopping on any mismatch. It
uses no network and no third-party package.

Two independent implementations check the deletion rule of
Section~\ref{sec:finite}, and they agree on all 74 surviving types
and 780 surviving pairs.
The program \texttt{classify.cpp} uses orthogonal vectors.
The program \texttt{crosscheck.cpp} uses direct projections and
simultaneous deletion rounds. It compares every surviving vertex and
edge. The script \texttt{templates.py} enumerates maximal cliques and
subset sums and compares the resulting families with the six planes.

A third implementation, \texttt{replication.cpp} and
\texttt{replication.py}, was written from the text of this paper and
shares no code with the first two. It repeats the deletion rule in simultaneous rounds, writes the
surviving graph and the smallest supports, and recomputes Table~\ref{tab:helpers},
the distances of Proposition~\ref{prop:six}, the construction of
Theorem~\ref{th:completion} on explicit bases, and the constructions of
Sections~\ref{sec:construction} and~\ref{sec:small} over several fields.

The scripts \texttt{witness.py} and \texttt{five.py} check the example
of Section~\ref{sec:four} and the five-trade construction in the proof
of Corollary~\ref{cor:five}. The script \texttt{targets.py} computes
Table~\ref{tab:helpers} in two ways and searches all legal trades to
depth six in Proposition~\ref{prop:six}. The script \texttt{completions.py}
checks both holdings for 640 changes of completion and the one-column
example. The script \texttt{orbits.py} compares the three classes
of Corollary~\ref{cor:orbits} with all 72 smallest supports. The
scripts \texttt{extremal.py} and \texttt{replay.py}
construct field examples and independently check both full bases on
fifteen instances. These sample calculations play no part in the proof
of Theorem~\ref{th:characteristic}.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\bibliographystyle{abbrv}
\bibliography{references}
\endgroup
\end{document}